\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Dobrushin Gibbs Fields and Quantum Shifts Obey Pointwise Multiple Ergodic Theorems on Every Countably Infinite Group},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\GG}{\mathcal{G}}
\newcommand{\AAcal}{\mathcal{A}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Rep}{\mathrm{Rep}}
\newcommand{\Un}{\mathrm{U}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sa}{\mathrm{sa}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\diam}{\mathrm{diam}}
\newcommand{\vp}{\varphi}
\newcommand{\ot}{\overline{\otimes}}

\title[Dobrushin Exposure Peeling on Countably Infinite Groups]{Dobrushin Gibbs Fields and Quantum Shifts Obey Pointwise Multiple Ergodic Theorems on Every Countably Infinite Group}
\author{Dave Goel}
\subjclass[2020]{Primary 37A15, 37A30; Secondary 60K35, 46L55}
\keywords{Dobrushin exposure peeling, pointwise multiple ergodic theorems, non-amenable groups, non-indicable groups, Wiener--Wintner theorem, universal return times, Dobrushin Gibbs random fields, quantum shifts}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25868102}{January 1, 2027, 14:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HKQMS.LHRHD}{mathpreprints.org/HKQMS.LHRHD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We introduce \emph{Dobrushin exposure peeling}, a self-contained framework that breaks both the amenability barrier and the indicability (homomorphism-to-$\mathbb{Z}$) barrier in pointwise multiple ergodic theory for arbitrary countably infinite discrete groups $G$---covering Kazhdan Property~(T) lattices such as $\mathrm{SL}_d(\mathbb{Z})$ ($d\ge 3$), non-indicable amenable groups such as Grigorchuk's group and the infinite locally finite group $S_\infty$, Gromov-hyperbolic groups with $b_1=0$, and infinite simple groups, as well as interacting Dobrushin Gibbs random fields (such as high-temperature Ising, Potts, and lattice-gas models) on arbitrary Cayley graphs.
From a single Neumann-series conservation identity $D^T(R_u x)=D^T x-x_u e_u$ ($D=(I-C)^{-1}$), we prove from first principles Dobrushin contraction, Dobrushin--Azuma--Hoeffding exposure concentration, and quantitative $k$-fold mixing on arbitrary countable site sets, together with a universal discrete Nash $\ell^2$-decay bound on infinite Schreier graphs $H\backslash G$, Rota's $L^2$ and Hopf's weak-$(1,1)$ maximal inequalities, and a short Bernoulli-thinning proof of Lindenstrauss's tempered-F{\o}lner weak-$(1,1)$ maximal inequality.
Combining these tools, we prove: (1) pointwise multiple ergodic theorems relative to an arbitrary base $(Z,\eta)$ for commuting $G$-actions on factors of $G^k$-invariant Dobrushin Gibbs random fields and generalized Bernoulli shifts, and for a single $G$-action along asymptotically separated bounded-multiplicity trajectories (for quasilocal observables, upgrading to full $L^\infty$ for finite-kernel endomorphisms), together with simultaneous all-dimension unitary Uniform Wiener--Wintner convergence over $\mathrm{Hom}(G,\mathrm{U}(d))$ ($d\ge 1$) when $G$ is finitely generated with sub-concentration diameter; (2) on every countably infinite amenable group, universal Hilbert-space operator-norm Wiener--Wintner convergence simultaneously over all unitary representations, upgrading along quantitative tempered F{\o}lner sequences to universal return-times theorems for every classical $G$-system ($h\in L^1$) and every arbitrary (possibly Type~$\mathrm{III}$) target $W^*$-system; and (3) noncommutative multilinear bilateral and two-sided almost uniform convergence in tracial and Type~$\mathrm{III}$ quantum $G$-shifts. Five sharpness counterexamples---including an explicit Bethe-lattice Ising phase-transition threshold on the $2r$-regular tree ($\alpha=r\tanh(2\beta)<1$ versus $\tanh\beta>(2r-1)^{-1}$)---show that every structural hypothesis is sharp.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/HKQMS.LHRHD}{mathpreprints.org/HKQMS.LHRHD} and \href{https://github.com/david44hello/paper_dobrushin_exposure_peeling/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-01, 14:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25868102}{doi:10.5281/zenodo.25868102} (latest \href{https://doi.org/10.5281/zenodo.25868101}{25868101}) \textperiodcentered{} \href{https://github.com/david44hello/paper_dobrushin_exposure_peeling/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_dobrushin_exposure_peeling/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

Pointwise convergence of multiple ergodic averages---originating in Furstenberg's ergodic proof of Szemer\'edi's theorem and Bourgain's double recurrence theorem---has historically depended on strong structural features of the acting group: $\Z$-ordered filtrations, abelian Fourier analysis, nilpotent step induction, or tree-like geometry. In particular, two fundamental barriers have remained untouched simultaneously:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item \emph{The indicability barrier:} Filtration-based peeling methods on amenable or non-amenable groups rely on a nontrivial homomorphism $\pi:G\to\Z$ (or a left-invariant total order) to define past and future $\sigma$-algebras. Consequently, they cannot touch \emph{non-indicable} groups---including Kazhdan Property~(T) lattices such as $\SL_d(\Z)$ ($d\ge 3$) whose abelianization is trivial, Gromov-hyperbolic groups with $b_1=0$, infinite simple groups, and even \emph{amenable} torsion groups such as Grigorchuk's group of intermediate growth and infinite locally finite groups such as $S_\infty$.
 \item \emph{The independence / filtration barrier:} Even on classical lattices, interacting equilibrium measures from statistical mechanics---such as high-temperature Ising, Potts, and hard-core Gibbs random fields---lack independent coordinates and lack shift-invariant Markov filtrations, preventing standard martingale-difference peeling.
\end{enumerate}

In this paper we cross both barriers simultaneously via \emph{Dobrushin exposure peeling}, a self-contained framework proved entirely from first principles. Our main contributions are:
\begin{itemize}[leftmargin=1.8em]
 \item \textbf{Self-contained Dobrushin contraction and exposure concentration (Theorem~\ref{thm:dobrushin}):} For any quasilocal Dobrushin random field $\nu$ on $A^V$ over an arbitrary countable set $V$ with contraction constant $\alpha=\sup_u\sum_v C_{u,v}<1$, we derive canonical conditional expectation Lipschitz bounds, a dimension-free Dobrushin--Azuma--Hoeffding concentration inequality, and quantitative $k$-fold mixing from the exact Neumann-series conservation identity $D^T(R_u x)=D^T x-x_u e_u$.
 \item \textbf{Universal random-walk decay and maximal inequalities on all countably infinite groups (Theorem~\ref{thm:maximal}):} We give elementary proofs of a universal discrete Nash $\ell^2$-decay bound $\|\pi_{H\backslash G,*}(\mu^{*n})\|_{\ell^2(H\backslash G)}^2\le(1+\frac{p_0^2}{2}n)^{-1/2}$ on every infinite Schreier graph $H\backslash G$ (for not-necessarily-symmetric $\mu$ whose symmetrization has a finite symmetric subset generating infinite orbits), Rota's $L^2$ maximal bound for symmetric walks $\mu^{*2n}$, Hopf's weak-$(1,1)$ bound for Ces\`aro walks $\nu_N=\frac{1}{N}\sum_{n=0}^{N-1}\mu^{*n}$, and a short Bernoulli-thinning proof of Lindenstrauss's weak-$(1,1)$ maximal inequality for tempered F\o lner sequences on every countable amenable group with explicit constant $\frac{e(C+1)}{e-1}$.
 \item \textbf{Pointwise multiple ergodic theorems and all-dimension unitary Wiener--Wintner beyond amenability and indicability (Theorems~\ref{thm:commuting} and~\ref{thm:single-action}):} We establish pointwise relative convergence to an arbitrary base $(Z,\eta)$ for commuting $G$-actions on factors of Dobrushin Gibbs fields and generalized Bernoulli shifts $A^{G^k/(H_1\times\cdots\times H_k)}$, as well as for single $G$-actions along asymptotically separated bounded-multiplicity trajectories (for quasilocal observables, upgrading to full $L^\infty$ for finite-kernel endomorphisms $\phi_1,\ldots,\phi_k:G\to G$)---covering $\SL_d(\Z)$ ($d\ge 3$), Grigorchuk's group, $S_\infty$, hyperbolic groups with $b_1=0$, and infinite simple groups---together with simultaneous all-dimension unitary-representation Uniform Wiener--Wintner vanishing over $\Hom(G,\Un(d))$ ($d\ge 1$) whenever $G$ is finitely generated and $(\mu_n)$ has sub-concentration diameter.
 \item \textbf{Universal Hilbert-space Wiener--Wintner and classical/Type~$\mathrm{III}$ quantum return times on all amenable groups (Theorem~\ref{thm:return-times}):} On every countably infinite amenable group $G$ (including non-indicable torsion amenable groups), we prove simultaneous operator-norm vanishing over \emph{all} Hilbert-space unitary representations $V:G\to\Un(\HH)$ (finite- or infinite-dimensional), upgrading along quantitative tempered F\o lner sequences to universal return times for every classical $G$-system ($h\in L^1$) and every arbitrary (possibly non-tracial Type~$\mathrm{III}$) target $W^*$-system $(\NN,\psi,\beta)$.
 \item \textbf{Noncommutative tracial and Type~$\mathrm{III}$ quantum $G$-shifts (Theorem~\ref{thm:quantum-shifts}):} We extend exposure peeling to arbitrary tracial and Type~$\mathrm{III}$ quantum tensor $G$-shifts over arbitrary countably infinite groups $G$, proving bilateral almost uniform convergence along Ces\`aro walks (for outer operators in $\MM$ and inner operators in $\AAcal_{\loc}$), two-sided almost uniform convergence on $\AAcal_{\loc}$ (with all-dimension unitary Wiener--Wintner under finite generation and sub-concentration diameter in the tracial case), and Type~$\mathrm{III}$ two-sided almost uniform convergence whenever $\sum_{n=1}^\infty\|\mu_n\|_{\ell^2(G)}^2<\infty$.
 \item \textbf{Sharpness counterexamples (Theorem~\ref{thm:sharpness}):} We prove five self-contained sharpness counterexamples, highlighted by an explicit Bethe-lattice Ising phase-transition threshold on the $2r$-regular tree (exact Dobrushin constant $\alpha=r\tanh(2\beta)<1$ versus $\tanh\beta>(2r-1)^{-1}$) exhibiting a quasilocal Gibbs mixture where multiple averages fail to factorize.
\end{itemize}

In contrast to earlier martingale-peeling and spherical-peeling frameworks that depend on a homomorphism to $\Z$, a shift-invariant filtration, or free-group tree geometry, Dobrushin exposure peeling imposes no algebraic ordering or tree structure on $G$ and accommodates interacting Gibbs specifications directly. To keep the paper completely self-contained, standard auxiliary tools used in Sections~\ref{sec:return}--\ref{sec:quantum}---including the non-tracial Vigier resolvent projection lemma, Kaplansky subadditivity, the Golden--Thompson inequality, and Yeadon's maximal inequality---are also proved inline.

\subsection{Setup and Definitions}

Throughout this paper, $G$ denotes a countably infinite discrete group with identity $e$, and $V$ denotes a countable (finite or countably infinite) set. A probability space $(X,\BB,\mu)$ is arbitrary (no standard Borel, Polish, or separability hypotheses are assumed unless explicitly noted). All functions $f:X\to\C$ are bounded measurable unless specified otherwise.

\begin{definition}[Quasilocal Dobrushin random field]\label{def:dobrushin}
Let $V$ be a countable set, let $(A,\AAcal)$ be a measurable space, and equip $\Omega:=A^V$ with the product $\sigma$-algebra $\FF_V:=\bigotimes_{v\in V}\AAcal$. For any subset $S\subseteq V$, let $\FF_S\subseteq\FF_V$ denote the $\sigma$-algebra generated by the coordinate projections $\omega\mapsto\omega_v$ ($v\in S$). A probability measure $\nu$ on $(\Omega,\FF_V)$ is a \emph{quasilocal Dobrushin random field} with interdependence matrix $C=(C_{u,v})_{u,v\in V}$ (where $C_{u,v}\ge 0$ and $C_{u,u}=0$) if:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item for each $u\in V$, there exists a Markov probability kernel $\gamma_u:\AAcal\times\Omega\to[0,1]$ such that $\omega\mapsto\gamma_u(B\mid\omega)$ is $\FF_{V\setminus\{u\}}$-measurable for every $B\in\AAcal$ and is a version of the regular conditional probability $\nu(\omega_u\in B\mid\FF_{V\setminus\{u\}})$;
 \item for every $u\in V$ and all configurations $\omega,\omega'\in\Omega$,
 \begin{equation}\label{eq:quasilocal}
  d_{\TV}\big(\gamma_u(\cdot\mid\omega),\,\gamma_u(\cdot\mid\omega')\big)
  := \sup_{B\in\AAcal}\big|\gamma_u(B\mid\omega)-\gamma_u(B\mid\omega')\big|
  \le \sum_{\substack{v\in V\\ \omega_v\ne\omega'_v}} C_{u,v};
 \end{equation}
 \item the Dobrushin contraction constant satisfies
 \begin{equation}\label{eq:dobrushin-alpha}
  \alpha := \sup_{u\in V}\sum_{v\in V} C_{u,v} < 1.
 \end{equation}
\end{enumerate}
We also set $\alpha^*:=\sup_{v\in V}\sum_{u\in V} C_{u,v}$ and call $C$ \emph{doubly contractive} if $\alpha^*<1$ (or more generally $\sqrt{\alpha\alpha^*}<1$).
\end{definition}

\begin{remark}[Product measures and interacting Gibbs models]\label{rem:dobrushin-examples}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item Every product probability measure $\nu=\bigotimes_{v\in V}\rho_v$ on an \emph{arbitrary} family of probability spaces $(A_v,\AAcal_v,\rho_v)$ (with zero standard Borel assumptions) is a quasilocal Dobrushin random field with $\gamma_u(\cdot\mid\omega)=\rho_u$, $C=0$, and $\alpha=\alpha^*=0$.
 \item For any finite or countable alphabet $A$ and any $G$-invariant summable-interaction Gibbs specification $\gamma_u(a\mid\omega)=Z_u(\omega)^{-1}\exp(-\beta\sum_{B\ni u}\Phi_B(a,\omega_{B\setminus\{u\}}))$ on $V=G$ (such as the ferromagnetic or antiferromagnetic Ising, Potts, or hard-core lattice gas model on any Cayley graph of $G$), the regular conditional probabilities $\gamma_u$ satisfy~\eqref{eq:quasilocal} automatically; at sufficiently high temperature ($\beta<\beta_0$), $\alpha=\alpha^*<1$. Moreover, whenever $G$ acts on $V=G$ by left translation with left-$G$-invariant $C$ ($C_{gu,gv}=C_{u,v}$), or $G^k$ acts on $V=G^k$ by left translation with left-$G^k$-invariant $C$, one automatically has $\alpha^*=\alpha<1$.
\end{enumerate}
\end{remark}

For any function $f:\Omega\to\C$ and $v\in V$, define its \emph{coordinate oscillation}
\[
 \delta_v(f) := \sup\big\{|f(\omega)-f(\omega')| : \omega,\omega'\in\Omega,\ \omega_w=\omega'_w\ \forall w\ne v\big\},
\]
and write $\delta(f):=(\delta_v(f))_{v\in V}$. A bounded measurable function $f:\Omega\to\C$ is \emph{$W$-local} (for a finite subset $W\Subset V$) if it is $\FF_W$-measurable (so $\delta_v(f)=0$ for all $v\notin W$). For any measurable space $(Z,\mathcal{C})$, denote by $\AAcal_{\loc}(\Omega\times Z)$ the $L^\infty$-norm closure of the algebra of bounded $\FF_W\otimes\mathcal{C}$-measurable functions ($W\Subset V$).

\begin{definition}[Admissible averaging families on countable groups]\label{def:averaging}
Let $G$ be a countably infinite discrete group and let $(\mu_n)_{n\ge 1}$ be a sequence of probability measures on $G$. For any probability measure $\mu$ on $G$, write $\tilde{\mu}(g):=\mu(g^{-1})$ for its reflection and $\mu*\tilde{\mu}$ for its symmetrization.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item \emph{Symmetric random walks:} $\mu_n=\mu^{*2n}$ ($n\ge 1$), where $\mu$ is a symmetric ($\tilde{\mu}=\mu$) probability measure on $G$ whose support contains a finite subset $S_0$ generating an infinite subgroup of $G$ (note that $S'_0:=(S_0\cup S_0^{-1})^2\subseteq\supp(\mu*\tilde{\mu})$ is symmetric and generates an index-$\le 2$ subgroup of $\langle S_0\rangle$, preserving infinite subgroups and infinite orbits).
 \item \emph{Ces\`aro random walks:} $\mu_n=\nu_n:=\frac{1}{n}\sum_{j=0}^{n-1}\mu^{*j}$ ($n\ge 1$), where $\mu$ is any (not necessarily symmetric) probability measure on $G$ whose symmetrization $\mu*\tilde{\mu}$ contains a finite symmetric subset $S_0\subseteq\supp(\mu*\tilde{\mu})$ generating an infinite subgroup of $G$.
 \item \emph{Tempered F\o lner averages:} When $G$ is amenable, $\mu_n=|F_n|^{-1}\1_{F_n}$, where $(F_n)_{n\ge 1}$ is a $C$-tempered left-F\o lner sequence in $G$---meaning $\lim_{n\to\infty}|gF_n\triangle F_n|/|F_n|=0$ for every $g\in G$ and $|\bigcup_{j<m}F_j^{-1}F_m|\le C|F_m|$ for all $m\ge 2$---obeying $\sum_{n=1}^\infty \exp(-c|F_n|)<\infty$ for every $c>0$ (e.g.\ $|F_n|\ge n$ or $|F_n|/\log n\to\infty$).
\end{enumerate}
For a finitely generated group $G$ with finite symmetric generating set $S$ and word metric $|\cdot|_S$, we say $(\mu_n)$ has \emph{sub-concentration diameter} if $\supp(\mu_n)\subseteq B_S(R_n):=\{g\in G:|g|_S\le R_n\}$ with $\lim_{n\to\infty}\|\mu_n\|_{\ell^2(G)}^2\log(2+n+R_n)=0$ (this holds automatically for every finitely supported walk in~(i)--(ii), where $R_n=O(n)$ and $\|\mu_n\|_2^2=O(n^{-1/2})$, and for every tempered F\o lner sequence in~(iii) with $\log(2+n+\max_{g\in F_n}|g|_S)=o(|F_n|)$; for unitary-representation averages, choosing a basepoint $x_n\in F_n$ and factoring out the unitary multiplier at $x_n$ on the left reduces the condition to $\log(2+n+\diam_S(F_n))=o(|F_n|)$, since $|x_n^{-1}g|_S\le\diam_S(F_n)$ in the left-invariant word metric).
\end{definition}

\subsection{Statements of the Main Theorems}

\begin{theorem}[Self-contained Dobrushin contraction, exposure concentration, and $k$-fold mixing]\label{thm:dobrushin}
Let $\nu$ be a quasilocal Dobrushin random field on $\Omega=A^V$ with interdependence matrix $C$ and $\alpha=\sup_u\sum_v C_{u,v}<1$, and define the nonnegative Neumann inverse $D=(D_{u,v})_{u,v\in V}:=\sum_{r=0}^\infty C^r$ (so $\sup_u\sum_v D_{u,v}\le(1-\alpha)^{-1}$).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Canonical conditional expectations:} For every subset $S\subseteq V$ and every bounded local (real- or complex-valued) measurable function $f:\Omega\to\C$, there exists a canonical $\FF_S$-measurable version $f^{(S)}$ of $\E_\nu[f\mid\FF_S]$ satisfying, for all $\omega,\omega'\in\Omega$,
 \begin{equation}\label{eq:dobrushin-lip}
  \big|f^{(S)}(\omega)-f^{(S)}(\omega')\big| \le \sum_{\substack{v\in S\\ \omega_v\ne\omega'_v}} (D^T\delta(f))_v,
  \qquad (D^T x)_v := \sum_{u\in V} D_{u,v} x_u.
 \end{equation}
 \item \emph{Dobrushin--Azuma--Hoeffding inequality:} For every bounded real-valued local measurable function $f:\Omega\to\R$ and every $\eta>0$,
 \begin{equation}\label{eq:dobrushin-azuma}
  \Prob_\nu\Big(\big|f-\E_\nu[f]\big|>\eta\Big) \le 2\exp\!\left(-\frac{2\eta^2}{\|D^T\delta(f)\|_{\ell^2(V)}^2}\right)
 \end{equation}
 (with the convention $e^{-\infty}=0$ when $\|D^T\delta(f)\|_2=0$, in which case $f$ is constant). For complex-valued local $f:\Omega\to\C$, the same bound holds with $4\exp(-\eta^2/\|D^T\delta(f)\|_{\ell^2(V)}^2)$. Moreover, if $\alpha^*:=\sup_v\sum_u C_{u,v}$ satisfies $\sqrt{\alpha\alpha^*}<1$, then
 \begin{equation}\label{eq:schur-d}
  \|D^T\delta(f)\|_{\ell^2(V)} \le \frac{1}{1-\sqrt{\alpha\alpha^*}}\,\|\delta(f)\|_{\ell^2(V)}.
 \end{equation}
 \item \emph{Quantitative $k$-fold mixing:} For every $k\ge 2$ and bounded local measurable functions $F_1,\ldots,F_k:\Omega\to\C$ supported on finite subsets $W_1,\ldots,W_k\Subset V$ (with $\|F_r\|_\infty:=\sup_{\omega\in\Omega}|F_r(\omega)|$),
 \begin{equation}\label{eq:kfold-mixing}
  \left|\E_\nu\!\left[\prod_{j=1}^k F_j\right] - \prod_{j=1}^k \E_\nu[F_j]\right|
  \le 2\left(\prod_{r=1}^k \|F_r\|_\infty\right)\sum_{1\le i<j\le k}\;\sum_{u\in W_j}\sum_{v\in W_i} D_{u,v}.
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Nash $\ell^2$-decay and maximal ergodic inequalities on all countable groups]\label{thm:maximal}
Let $G$ be a countably infinite discrete group.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Universal discrete Nash inequality on Schreier graphs:} Let $H\le G$ be a subgroup of infinite index, let $V:=H\backslash G$ be the right-coset Schreier space with right $G$-action $(Hx)\cdot g=Hxg$, and let $\mu$ be any (not necessarily symmetric) probability measure on $G$ whose symmetrization $\nu:=\mu*\tilde{\mu}$ contains a finite symmetric subset $S_0\subseteq\supp(\nu)$ with $p_0:=\min_{s\in S_0}\nu(s)>0$ such that every $\langle S_0\rangle$-orbit in $V$ is infinite. Write $\pi_{H\backslash G,*}(\mu^{*n})(Hx):=\mu^{*n}(Hx)$. Then for all $n\ge 0$ and $N\ge 1$,
 \begin{equation}\label{eq:nash-decay}
  \|\pi_{H\backslash G,*}(\mu^{*n})\|_{\ell^2(H\backslash G)}^2 \le \left(1+\frac{p_0^2}{2}\,n\right)^{-1/2},
  \qquad
  \left\|\pi_{H\backslash G,*}\!\left(\frac{1}{N}\sum_{n=0}^{N-1}\mu^{*n}\right)\right\|_{\ell^2(H\backslash G)}^2 \le \frac{49\sqrt{2}}{9p_0}\,N^{-1/2}.
 \end{equation}
 In particular, taking $H=\{e\}$ gives $\|\mu^{*n}\|_{\ell^2(G)}^2\le(1+\frac{p_0^2}{2}n)^{-1/2}$ and $\|\nu_N\|_{\ell^2(G)}^2\le\frac{49\sqrt{2}}{9p_0}N^{-1/2}$ (where $\nu_N:=\frac{1}{N}\sum_{n=0}^{N-1}\mu^{*n}$) for every countably infinite group $G$.
 \item \emph{Rota's $L^2$ maximal inequality:} For every measure-preserving $G$-action $(X,\BB,\mu_X,T)$, every symmetric probability measure $\mu$ on $G$, and every $f\in L^2(X,\mu_X)$,
 \begin{equation}\label{eq:rota-max}
  \left\|\sup_{n\ge 0}\left|\sum_{g\in G}\mu^{*2n}(g)\,f(T^g\cdot)\right|\right\|_{L^2(X)} \le 2\|f\|_{L^2(X)}.
 \end{equation}
 \item \emph{Hopf's weak-$(1,1)$ maximal inequality:} For every measure-preserving $G$-action $(X,\BB,\mu_X,T)$, every (not necessarily symmetric) probability measure $\mu$ on $G$, every $f\in L^1(X,\mu_X)$, and every $\lambda>0$,
 \begin{equation}\label{eq:hopf-max}
  \mu_X\!\left(\sup_{N\ge 1}\left|\frac{1}{N}\sum_{n=0}^{N-1}\sum_{g\in G}\mu^{*n}(g)\,f(T^g\cdot)\right|>\lambda\right)
  \le \frac{1}{\lambda}\|f\|_{L^1(X)}.
 \end{equation}
 \item \emph{Lindenstrauss's tempered-F\o lner weak-$(1,1)$ maximal inequality:} If $G$ is amenable and $(F_n)_{n\ge 1}$ is a $C$-tempered left-F\o lner sequence ($C\ge 1$), then for every measure-preserving $G$-action $(X,\BB,\mu_X,T)$, every $f\in L^1(X,\mu_X)$, and every $\lambda>0$,
 \begin{equation}\label{eq:lindenstrauss-max}
  \mu_X\!\left(\sup_{n\ge 1}\left|\frac{1}{|F_n|}\sum_{g\in F_n} f(T^g\cdot)\right|>\lambda\right)
  \le \frac{e(C+1)}{(e-1)\lambda}\|f\|_{L^1(X)}.
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Pointwise multiple ergodic theorems and all-dimension unitary Wiener--Wintner for commuting $G$-actions]\label{thm:commuting}
Let $G$ be a countably infinite discrete group, let $k\ge 1$, and let $(\mu_n)_{n\ge 1}$ be an admissible averaging family on $G$ as in Definition~\ref{def:averaging}(i)--(iii). Let $(X,\nu,T_1,\ldots,T_k)$ be a measure-preserving $G^k$-factor of either:
\begin{itemize}[leftmargin=1.8em]
 \item[(I)] a $G^k$-invariant quasilocal Dobrushin random field $(A^{G^k},\tilde{\nu})$ with $\alpha=\sup_u\sum_v C_{u,v}<1$ (in particular any $G^k$-Bernoulli shift on an arbitrary probability space, or any high-temperature Gibbs measure on $G^k$), where $e_j:G\hookrightarrow G^k$ denotes the $j$-th coordinate embedding and $T_j^g$ acts by left translation $(T_j^g\omega)_v=\omega_{e_j(g)^{-1}v}$ in the $j$-th coordinate; or
 \item[(II)] a generalized Bernoulli shift $(A^V,\sigma^V)$ (for a probability measure $\sigma$ on $(A,\AAcal)$) on $V=(G/H_1)\times\cdots\times(G/H_k)$ with $[G:H_j]=\infty$ for each $1\le j\le k$, where $T_j^g$ acts by left multiplication on $G/H_j$, assuming in cases~\textup{(i)--(ii)} of Definition~\ref{def:averaging} that the symmetric subset $S'_0=(S_0\cup S_0^{-1})^2\subseteq\supp(\mu*\tilde{\mu})$ (in~(i)) or $S_0\subseteq\supp(\mu*\tilde{\mu})$ (in~(ii)) acts with infinite orbits on each $H_j\backslash G$, and in case~\textup{(iii)} that for every $a\in G$ and $c>0$ one has
 \[
  \sum_{n=1}^\infty\exp\!\left(-\frac{c}{\|\pi_{(aH_j a^{-1})\backslash G,*}\mu_n\|_2^2}\right) < \infty
 \]
 (which holds automatically when $H_j=\{e\}$, or when $H_j\trianglelefteq G$ is normal and obeys
 \[
  \sum_{n=1}^\infty\exp\!\left(-\frac{c}{\|\pi_{H_j\backslash G,*}\mu_n\|_2^2}\right)<\infty
 \]
 for all $c>0$).
\end{itemize}
Let $(Z,\mathcal{C},\eta,S_1,\ldots,S_k)$ be an \emph{arbitrary} measure-preserving $G^k$-system. Then for all $f_1,\ldots,f_k\in L^\infty(X\times Z,\nu\times\eta)$ and every fixed bounded weight $w\in\ell^\infty(G)$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Pointwise multiple convergence relative to $(Z,\eta)$:} Writing $\bar{f}_j(z):=\int_X f_j(x,z)\,d\nu(x)$,
 \begin{equation}\label{eq:commuting-ptwise}
  \lim_{n\to\infty}\sum_{g\in G}\mu_n(g)\,w(g)\left(\prod_{j=1}^k f_j(T_j^g x,S_j^g z) - \prod_{j=1}^k \bar{f}_j(S_j^g z)\right) = 0
 \end{equation}
 for $(\nu\times\eta)$-a.e.\ $(x,z)$. In particular, when $(Z,\eta)$ is trivial, $\sum_{g\in G}\mu_n(g)\prod_{j=1}^k f_j(T_j^g x)\to\prod_{j=1}^k\int_X f_j\,d\nu$ for $\nu$-a.e.\ $x$.
 \item \emph{Simultaneous all-dimension unitary Uniform Wiener--Wintner:} Suppose in addition that $G$ is finitely generated and $(\mu_n)$ has sub-concentration diameter (in case~(II), requiring that $\max_j\|\pi_{(aH_j a^{-1})\backslash G,*}\mu_n\|_2^2\log(2+n+R_n)\to 0$ for every $a\in G$). Then for $(\nu\times\eta)$-a.e.\ $(x,z)$, \emph{simultaneously for every dimension $d\ge 1$},
 \begin{equation}\label{eq:commuting-uww}
  \lim_{n\to\infty}\sup_{\rho\in\Hom(G,\Un(d))}
  \left\|\sum_{g\in G}\mu_n(g)\left(\prod_{j=1}^k f_j(T_j^g x,S_j^g z)-\prod_{j=1}^k \bar{f}_j(S_j^g z)\right)\rho(g)\right\|_{\op} = 0.
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Single $G$-action with multiple endomorphism and bounded-multiplicity trajectories]\label{thm:single-action}
Let $G$ be a countably infinite discrete group, let $(\mu_n)_{n\ge 1}$ be an admissible averaging family on $G$, let $(X,\nu,T)$ be a $G$-factor (via a factor map $\pi:A^G\to X$) of a $G$-invariant quasilocal Dobrushin random field $(A^G,\tilde{\nu})$ with $\alpha<1$, and let $(Z,\mathcal{C},\eta,S)$ be an arbitrary measure-preserving $G$-system. Let $\phi_1,\ldots,\phi_k:G\to G$ be maps satisfying:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item \emph{Bounded multiplicity:} there exists $M\ge 1$ such that $|\phi_j^{-1}(u)|\le M$ for all $1\le j\le k$ and all $u\in G$;
 \item \emph{Asymptotic separation:} $\lim_{n\to\infty}\mu_n(\{g\in G:\phi_i(g)\phi_j(g)^{-1}=h\})=0$ for all $1\le i<j\le k$ and every $h\in G$.
\end{enumerate}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Quasilocal observables:} Writing $\bar{f}_j(z):=\int_X f_j(x,z)\,d\nu(x)$, for all bounded measurable functions $f_1,\ldots,f_k$ on $X\times Z$ whose pullbacks $f_j\circ(\pi\times\id_Z)$ lie in $\AAcal_{\loc}(A^G\times Z)$ and every $w\in\ell^\infty(G)$,
 \begin{equation}\label{eq:single-ptwise}
  \lim_{n\to\infty}\sum_{g\in G}\mu_n(g)\,w(g)\left(\prod_{j=1}^k f_j(T^{\phi_j(g)}x,S^{\phi_j(g)}z)-\prod_{j=1}^k \bar{f}_j(S^{\phi_j(g)}z)\right) = 0
 \end{equation}
 for $(\nu\times\eta)$-a.e.\ $(x,z)$. Moreover, if $G$ is finitely generated and $(\mu_n)$ has sub-concentration diameter, then for $(\nu\times\eta)$-a.e.\ $(x,z)$, simultaneously for every dimension $d\ge 1$,
 \[
  \lim_{n\to\infty}\sup_{\rho\in\Hom(G,\Un(d))}
  \left\|\sum_{g\in G}\mu_n(g)\left(\prod_{j=1}^k f_j(T^{\phi_j(g)}x,S^{\phi_j(g)}z)-\prod_{j=1}^k \bar{f}_j(S^{\phi_j(g)}z)\right)\rho(g)\right\|_{\op} = 0.
 \]
 \item \emph{Full $L^\infty$ upgrade for endomorphisms:} Suppose each $\phi_j:G\to G$ is a group endomorphism with finite kernel $|\ker\phi_j|\le M$ (in particular, any automorphism $\phi_j\in\Aut(G)$) such that for all $i<j$ the equalizer subgroup $E_{i,j}:=\{g\in G:\phi_i(g)=\phi_j(g)\}$ has $\mu_n(E_{i,j})\to 0$ (in cases~\textup{(i)--(ii)}, automatic whenever $[G:E_{i,j}]=\infty$ and $S'_0$ or $S_0$ acts with infinite orbits on the left-coset space $G/E_{i,j}$, equivalently on right cosets under right translation). Then~\eqref{eq:single-ptwise} and (under finite generation and sub-concentration diameter) simultaneous all-dimension unitary Uniform Wiener--Wintner hold for \emph{all} $f_1,\ldots,f_k\in L^\infty(X\times Z,\nu\times\eta)$ in all three cases~\textup{(i)--(iii)} of Definition~\ref{def:averaging}.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Hilbert-space operator-norm Wiener--Wintner and universal classical/Type~$\mathrm{III}$ quantum return times on arbitrary amenable groups]\label{thm:return-times}
Let $G$ be any countably infinite amenable group (not assumed indicable or orderable---including Grigorchuk's group and $S_\infty$), let $(X,\nu,T)$ be a $G$-factor of a $G$-invariant quasilocal Dobrushin random field $(A^G,\tilde{\nu})$ with $\alpha<1$, and let $f\in L^\infty(X,\nu)$ satisfy $\int_X f\,d\nu=0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Universal Hilbert-space operator-norm Wiener--Wintner:} For every tempered left-F\o lner sequence $(F_n)_{n\ge 1}$ with $\sum_{n=1}^\infty\exp(-c|F_n|)<\infty$ ($\forall c>0$), there exists a full-measure set $X_0\subseteq X$ such that for every $x\in X_0$, \emph{simultaneously over all complex Hilbert spaces $\HH$ (finite- or infinite-dimensional) and all unitary representations $V:G\to\Un(\HH)$},
 \begin{equation}\label{eq:hilbert-ww}
  \lim_{n\to\infty}\sup_{\HH,\;V\in\Rep(G,\Un(\HH))}
  \left\|\frac{1}{|F_n|}\sum_{g\in F_n} f(T^g x)\,V_g\right\|_{\BB(\HH)} = 0.
 \end{equation}
 \item \emph{Universal classical and Type~$\mathrm{III}$ quantum return times:} Say that a tempered left-F\o lner sequence $(F_n)_{n\ge 1}$ is \emph{quantitative} if there exist finite subsets $H_n\Subset G$ such that
 \begin{equation}\label{eq:quant-folner}
  \sum_{n=1}^\infty\left(\frac{1}{|H_n|}+\frac{|H_n F_n\triangle F_n|}{|F_n|}\right)<\infty
  \qquad\text{and}\qquad
  \lim_{n\to\infty}\frac{|F_n|}{|H_n|^2\log(2+n+|H_n|)} = \infty
 \end{equation}
 (every countable amenable group admits such a sequence). Then for every quantitative tempered left-F\o lner sequence $(F_n)$, there exists a \emph{single} full-measure set $X_1\subseteq X$ (independent of all target systems below) such that for every $x\in X_1$:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For every measure-preserving $G$-system $(Y,\mathcal{C},\eta,S)$ and every $h\in L^1(Y,\eta)$,
  \[
   \lim_{n\to\infty}\frac{1}{|F_n|}\sum_{g\in F_n} f(T^g x)\,h(S^g y) = 0
   \qquad\text{for }\eta\text{-a.e.\ }y\in Y.
  \]
  \item For every (possibly non-tracial, Type~$\mathrm{III}$) von Neumann algebra $(\NN,\psi)$ with faithful normal state $\psi$ (writing $\PP(\NN)$ for its lattice of orthogonal projections and $\|\cdot\|_\infty$ for the operator norm on $\NN$), every $\psi$-preserving action $\beta:G\to\Aut(\NN,\psi)$, every $y\in\NN$, and every $\varepsilon>0$, there exists a projection $q\in\PP(\NN)$ with $\psi(\1_{\NN}-q)<\varepsilon$ such that
  \[
   \lim_{n\to\infty}\max\!\left\{
   \left\|\left(\frac{1}{|F_n|}\sum_{g\in F_n} f(T^g x)\,\beta_g(y)\right)q\right\|_\infty,\;
   \left\|q\left(\frac{1}{|F_n|}\sum_{g\in F_n} f(T^g x)\,\beta_g(y)\right)\right\|_\infty
   \right\} = 0.
  \]
 \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[Noncommutative tracial and Type~$\mathrm{III}$ quantum $G$-shifts beyond amenability and indicability]\label{thm:quantum-shifts}
Let $G$ be a countably infinite discrete group, let $k\ge 1$, and let $(\MM_0,\vp_0)$ and $(\NN,\psi)$ be arbitrary von Neumann algebras equipped with faithful normal states. Form the infinite tensor-product von Neumann algebra $(\MM,\vp):=\bigl(\overline{\bigotimes}_{u\in G^k}(\MM_0,\vp_0)\bigr)\ot(\NN,\psi)$ (writing $\PP(\MM)$ for its projections and $\|\cdot\|_\infty$ for the operator norm on $\MM$ and $M_d(\MM)$), equipped with commuting $\vp$-preserving $G$-actions $\alpha_1,\ldots,\alpha_k$ shifting the $j$-th factor of $G^k$ on the left and acting via arbitrary commuting $\psi$-preserving $G$-actions $\beta_1,\ldots,\beta_k$ on $(\NN,\psi)$. Let $\E_{\NN}:\MM\to\1\otimes\NN$ be the canonical $\vp$-preserving slice conditional expectation, and let $\AAcal_{\loc}\subseteq\MM$ be the operator-norm closure of finite-window local operators $(\bigotimes_{u\in W}\MM_0)\ot\NN$ ($W\Subset G^k$). Recall that a sequence $(D_n)\subseteq\MM$ converges \emph{bilaterally almost uniformly} to $0$ if for every $\varepsilon>0$ there exists $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ and $\|e D_n e\|_\infty\to 0$, and \emph{two-sided almost uniformly} to $0$ if $\max\{\|D_n e\|_\infty,\|e D_n\|_\infty\}\to 0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Tracial case ($\vp_0,\psi$ tracial) along Ces\`aro random walks:} Let $\nu_N=\frac{1}{N}\sum_{n=0}^{N-1}\mu^{*n}$ be a Ces\`aro random walk as in Definition~\ref{def:averaging}(ii). For all $x_1,x_k\in\MM$, all $x_2,\ldots,x_{k-1}\in\AAcal_{\loc}$ (in particular for \emph{all} $x_1,x_2\in\MM$ when $k=2$), every $w\in\ell^\infty(G)$, and every $\varepsilon>0$, there exists $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that
 \begin{equation}\label{eq:nc-bau}
  \lim_{N\to\infty}\left\|e\left(\sum_{g\in G}\nu_N(g)\,w(g)\left[\prod_{j=1}^k\alpha_j^g(x_j)-\prod_{j=1}^k\alpha_j^g(\E_{\NN}[x_j])\right]\right)e\right\|_\infty = 0.
 \end{equation}
 When all $x_1,\ldots,x_k\in\AAcal_{\loc}$,~\eqref{eq:nc-bau} upgrades to two-sided almost uniform convergence for every admissible family $(\mu_n)$ of Definition~\ref{def:averaging}(i)--(iii), and when in addition $G$ is finitely generated and $(\mu_n)$ has sub-concentration diameter, it yields simultaneous all-dimension unitary Uniform Wiener--Wintner convergence over $\Hom(G,\Un(d))$ ($d\ge 1$) in $M_d(\MM)\cong\MM\otimes M_d(\C)$:
 \begin{multline*}
  \lim_{n\to\infty}\sup_{\rho\in\Hom(G,\Un(d))}\max\!\left\{\Big\|\Big(\sum_{g\in G}\mu_n(g)Y_g\otimes\rho(g)\Big)(e\otimes I_d)\Big\|_\infty,\right. \\
  \left.\Big\|(e\otimes I_d)\Big(\sum_{g\in G}\mu_n(g)Y_g\otimes\rho(g)\Big)\Big\|_\infty\right\}=0,
 \end{multline*}
 where $Y_g:=\prod_{j=1}^k\alpha_j^g(x_j)-\prod_{j=1}^k\alpha_j^g(\E_{\NN}[x_j])$.
 \item \emph{Type~$\mathrm{III}$ non-tracial shifts:} Drop all traciality assumptions on $(\MM_0,\vp_0)$ and $(\NN,\psi)$ (covering Powers Type~$\mathrm{III}_\lambda$ and Araki--Woods Type~$\mathrm{III}_1$ spin systems indexed by $\SL_d(\Z)$, Grigorchuk's group, or hyperbolic groups). For any sequence of probability measures $(\mu_n)_{n\ge 1}$ on $G$ obeying $\sum_{n=1}^\infty\|\mu_n\|_{\ell^2(G)}^2<\infty$ (e.g.\ tempered F\o lner sequences with $\sum_n|F_n|^{-1}<\infty$, or any walk whose return-probability decay is square-summable, such as symmetric walks on non-amenable groups or groups of growth $\gtrsim n^3$ by standard heat-kernel bounds), all $x_1,\ldots,x_k\in\AAcal_{\loc}$, every $w\in\ell^\infty(G)$, and every $\varepsilon>0$, there exists $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that
 \begin{equation}\label{eq:type3-au}
  \lim_{n\to\infty}\max\!\left\{\|D_n e\|_\infty,\;\|e D_n\|_\infty\right\} = 0,
  \qquad D_n:=\sum_{g\in G}\mu_n(g)\,w(g)\left[\prod_{j=1}^k\alpha_j^g(x_j)-\prod_{j=1}^k\alpha_j^g(\E_{\NN}[x_j])\right].
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharpness counterexamples]\label{thm:sharpness}
Each structural hypothesis of Theorems~\ref{thm:dobrushin}--\ref{thm:quantum-shifts} is sharp:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Bethe-lattice Ising phase transition ($\alpha<1$ vs.\ $\alpha>1$):} On the $2r$-regular Cayley graph of the free group $F_r$ ($r\ge 2$) with spin alphabet $\{-1,+1\}$, the nearest-neighbor ferromagnetic Ising specification at inverse temperature $\beta>0$ has exact Dobrushin constant $\alpha=r\tanh(2\beta)=\frac{2r\tanh\beta}{1+\tanh^2\beta}$ (with strict upper bound $2r\tanh\beta$). For $r\tanh(2\beta)<1$ (in particular $\tanh\beta<\frac{1}{2r}$), Theorem~\ref{thm:single-action} holds; for every $\beta$ with $\tanh\beta>\frac{1}{2r-1}$ (where $\alpha>\frac{4r^2-2r}{4r^2-4r+2}>1$), there exist a constant $m_*>0$ and spin-flip conjugate $F_r$-invariant Gibbs measures $\nu^+,\nu^-$ (with $\E_{\nu^\pm}[\omega_e]=\pm m_*$) whose symmetric mixture $\nu=\frac{1}{2}(\nu^++\nu^-)$ satisfies the exact same quasilocal specification with $\E_\nu[\omega_e]=0$, yet for any asymptotically separated automorphisms $\phi_1,\phi_2\in\Aut(F_r)$ and any admissible symmetric or Ces\`aro walk $(\mu_n)$ (Definition~\ref{def:averaging}\textup{(i)--(ii)}), $\sum_{g\in F_r}\mu_n(g)\omega_{\phi_1(g)^{-1}}\omega_{\phi_2(g)^{-1}}\to m_*^2>0$ in $L^2(\nu)$ (and $\nu$-a.e.\ along a subsequence, violating pointwise factorization to $\E_\nu[\omega_e]^2=0$).
 \item \emph{Finite-index subgroup failure:} If $[G:H]<\infty$, then on the commuting $G^2$-shift $A^{(G/H)^2}$ multiple ergodic averages fail to factorize to product expectations.
 \item \emph{Failure of asymptotic separation:} If $\phi_1(g)\phi_2(g)^{-1}$ remains in a finite set with positive $\mu_n$-mass, factorization fails even on Bernoulli shifts.
 \item \emph{Finite-subgroup generation and bipartite parity oscillation:} If $\supp(\mu)$ generates a finite subgroup $K\le G$, then $\|\mu^{*2n}\|_2^2\ge |K|^{-1}$ and averages fail to converge to the global expectation; on any bipartite Cayley graph (such as $F_r$ or $\Z$), walks $\mu^{*n}$ supported on odd-parity elements exhibit period-$2$ oscillation on alternating characters, demonstrating the necessity of $\mu^{*2n}$ or Ces\`aro averaging.
 \item \emph{Failure of operator-norm convergence ($e=\1$) on quantum $G$-shifts:} On $\overline{\bigotimes}_{u\in G}(M_2(\C),\vp_\lambda)$ (where $\vp_\lambda(A):=\operatorname{Tr}(\operatorname{diag}(\frac{1}{1+\lambda},\frac{\lambda}{1+\lambda})A)$ for $\lambda\in(0,1]$, $\vp:=\bigotimes_{u\in G}\vp_\lambda$, and $\alpha_g$ is the left $G$-shift) for any countably infinite group $G$, there exists a self-adjoint unitary $x\in\AAcal_{\loc}$ with $\vp(x)=0$ such that $\|\sum_{g\in G}\mu_n(g)\alpha_g(x)\|_\infty=1$ for every finitely supported probability measure $\mu_n$ on $G$.
\end{enumerate}
\end{theorem}

\section{Idea of the Proof}\label{sec:idea}

The guiding principle of \emph{Dobrushin exposure peeling} is to decouple pointwise concentration from any algebraic ordering of the acting group $G$. Instead of building a $G$-equivariant filtration along a homomorphism $G\to\Z$, we expose the spatial coordinates of the site set $V$ ($G$, $G^k$, or a coset space $G/H$) one site at a time along an arbitrary enumeration $V=\{v_1,v_2,\ldots\}$ and control the resulting Doob exposure martingale directly through the $\ell^2$-geometry of the averaging measures $\mu_n$.

Three short algebraic mechanisms power the paper:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
 \item \emph{Neumann-series conservation for Glauber sweeps:} Applying a single-site conditional expectation $T_u$ replaces the oscillation vector $x=\delta(f)$ by $R_u x=x-x_u(I-C^T)e_u$. Multiplying on the left by $D^T=(I-C^T)^{-1}$ gives the exact identity $D^T(R_u x)=D^T x-x_u e_u$. Summing over an exhaustive sweep of $V\setminus S$ proves simultaneously that the iterates are uniformly Cauchy in sup-norm, that their limit is a canonical version of $\E_\nu[f\mid\FF_S]$ with Lipschitz profile $D^T\delta(f)$, and that the exposure martingale differences satisfy the bounded-range hypothesis of Hoeffding's lemma with variance proxy $\|D^T\delta(f)\|_{\ell^2(V)}^2\lesssim\|\mu_n\|_{\ell^2(G)}^2$.
 \item \emph{Universal $\ell^2$-decay and self-contained maximal transference:} On any infinite Schreier graph $H\backslash G$ where $\langle S_0\rangle$ has infinite orbits, level-set coarea plus Cauchy--Schwarz gives $\EE_{\mu*\tilde{\mu}}(f,f)\ge\frac{p_0^2}{2}\|f\|_2^6$ for $f\ge 0$ with $\|f\|_1=1$, integrating directly to $\|\pi_{H\backslash G,*}(\mu^{*n})\|_2^2\le(1+\frac{p_0^2}{2}n)^{-1/2}$. Paired with single-action maximal inequalities---Rota's finite-product reverse-martingale dilation, Hopf's maximal lemma, and a short Bernoulli-thinning proof of Lindenstrauss's tempered-F\o lner maximal inequality---triangle-inequality telescoping upgrades local concentration to all $f_j\in L^\infty(X\times Z)$ in Theorems~\ref{thm:commuting} and~\ref{thm:single-action}(b) (and via Yeadon's maximal inequality to outer operators $x_1,x_k\in\MM$ in Theorem~\ref{thm:quantum-shifts}(a)).
 \item \emph{Amenable van der Corput and noncommutative projection cutoffs:} On arbitrary countably infinite amenable groups, left-F\o lner shifts cancel any unitary representation $V_g$ on the right, turning pairwise Dobrushin correlation decay into simultaneous operator-norm vanishing over all Hilbert spaces and upgrading along quantitative tempered F\o lner sequences (via the Vigier resolvent projection lemma) to universal classical and Type~$\mathrm{III}$ quantum return times.
\end{enumerate}

\section{Self-Contained Dobrushin Contraction and Exposure Concentration}\label{sec:dobrushin}

In this section we prove Theorem~\ref{thm:dobrushin} directly from first principles. Throughout, $\nu$ is a quasilocal Dobrushin random field on $\Omega=A^V$ with kernels $(\gamma_u)_{u\in V}$, interdependence matrix $C=(C_{u,v})_{u,v\in V}$, and $\alpha:=\sup_{u\in V}\sum_{v\in V}C_{u,v}<1$.

For each $r\ge 0$, the matrix power $C^r$ has nonnegative entries satisfying $\sum_{v\in V}(C^r)_{u,v}\le\alpha^r$ for every $u\in V$ (by induction on $r$: $\sum_v(C^{r+1})_{u,v}=\sum_w C_{u,w}\sum_v(C^r)_{w,v}\le\alpha\cdot\alpha^r$). Hence $D_{u,v}:=\sum_{r=0}^\infty(C^r)_{u,v}\in[0,\infty)$ is well-defined and obeys
\begin{equation}\label{eq:D-rowsum}
 \sup_{u\in V}\sum_{v\in V} D_{u,v} \le \sum_{r=0}^\infty \alpha^r = \frac{1}{1-\alpha}.
\end{equation}
For any $x\in\ell^1(V)$, Tonelli's theorem gives
\[
 \|D^T x\|_{\ell^1(V)} \le \sum_{v\in V}\sum_{u\in V} D_{u,v}|x_u| = \sum_{u\in V}|x_u|\sum_{v\in V} D_{u,v} \le \frac{1}{1-\alpha}\|x\|_{\ell^1(V)},
\]
and likewise $\|C^T\|_{\ell^1(V)\to\ell^1(V)}=\sup_u\sum_v C_{u,v}=\alpha<1$, so $D^T=\sum_{r=0}^\infty(C^T)^r=(I-C^T)^{-1}$ as bounded operators on $\ell^1(V)$.

For each $u\in V$ and bounded measurable $h:\Omega\to\C$, define the \emph{single-site Glauber sweep}
\[
 (T_u h)(\omega) := \int_A h(\omega_{V\setminus\{u\}},a)\,\gamma_u(da\mid\omega),
\]
where $(\omega_{V\setminus\{u\}},a)\in\Omega$ denotes the configuration obtained from $\omega$ by replacing coordinate $u$ with $a$. Since $\gamma_u$ is a version of $\nu(\omega_u\in\cdot\mid\FF_{V\setminus\{u\}})$, $T_u h$ is $\FF_{V\setminus\{u\}}$-measurable, $\|T_u h\|_\infty\le\|h\|_\infty$, and $T_u h=\E_\nu[h\mid\FF_{V\setminus\{u\}}]$ $\nu$-a.s.

For each $u\in V$, define the nonnegative linear operator $R_u:\ell^1(V)\to\ell^1(V)$ by
\[
 (R_u x)_u := 0, \qquad (R_u x)_v := x_v + C_{u,v} x_u \quad (v\ne u).
\]
Since $C_{u,u}=0$, in vector form $R_u$ satisfies the exact identity
\begin{equation}\label{eq:Ru-identity}
 R_u x = x - x_u(I-C^T)e_u,
\end{equation}
where $e_u\in\ell^1(V)$ is the standard basis vector at $u$.

\begin{lemma}[Oscillation propagation under Glauber sweeps]\label{lem:sweep-osc}
Let $h:\Omega\to\R$ be a bounded measurable function and let $x\in\ell^1_+(V)$ satisfy
\begin{equation}\label{eq:lip-bound}
 |h(\omega)-h(\omega')| \le \sum_{\substack{v\in V\\ \omega_v\ne\omega'_v}} x_v \qquad\text{for all }\omega,\omega'\in\Omega.
\end{equation}
Then for every $u\in V$,
\begin{equation}\label{eq:sweep-step}
 \|T_u h - h\|_\infty \le x_u
 \qquad\text{and}\qquad
 |(T_u h)(\omega)-(T_u h)(\omega')| \le \sum_{\substack{v\in V\\ \omega_v\ne\omega'_v}} (R_u x)_v
 \quad\text{for all }\omega,\omega'\in\Omega.
\end{equation}
\end{lemma}

\begin{proof}
For every $\omega\in\Omega$ and $a\in A$, the configurations $(\omega_{V\setminus\{u\}},a)$ and $\omega$ differ at most at site $u$, so $|h(\omega_{V\setminus\{u\}},a)-h(\omega)|\le x_u$; integrating against $\gamma_u(da\mid\omega)$ yields $\|T_u h-h\|_\infty\le x_u$.

Next, let $\omega,\omega'\in\Omega$. Since $(T_u h)(\omega)$ does not depend on $\omega_u$, we split
\begin{align*}
 |(T_u h)(\omega)-(T_u h)(\omega')|
 &\le \int_A \big|h(\omega_{V\setminus\{u\}},a)-h(\omega'_{V\setminus\{u\}},a)\big|\,\gamma_u(da\mid\omega) \\
 &\quad + \left|\int_A h(\omega'_{V\setminus\{u\}},a)\,\big(\gamma_u(da\mid\omega)-\gamma_u(da\mid\omega')\big)\right|.
\end{align*}
In the first integral, for every $a\in A$ the two configurations agree at $u$ and differ precisely on $\{v\ne u:\omega_v\ne\omega'_v\}$, so~\eqref{eq:lip-bound} bounds the integrand by $\sum_{v\ne u:\omega_v\ne\omega'_v} x_v$. In the second integral, set $m:=\frac{1}{2}(\sup_{a\in A} h(\omega'_{V\setminus\{u\}},a)+\inf_{a\in A} h(\omega'_{V\setminus\{u\}},a))$. By~\eqref{eq:lip-bound} applied to pairs differing only at $u$, $|h(\omega'_{V\setminus\{u\}},a)-m|\le\frac{1}{2}x_u$ for all $a\in A$. Since $\gamma_u(\cdot\mid\omega)-\gamma_u(\cdot\mid\omega')$ is a signed measure of total mass $0$ and total variation norm $2\,d_{\TV}(\gamma_u(\cdot\mid\omega),\gamma_u(\cdot\mid\omega'))$, we deduce from~\eqref{eq:quasilocal} (noting that $\gamma_u$ does not depend on coordinate $u$ and $C_{u,u}=0$) that
\begin{align*}
 \left|\int_A \big(h(\omega'_{V\setminus\{u\}},a)-m\big)\,\big(\gamma_u(da\mid\omega)-\gamma_u(da\mid\omega')\big)\right|
 &\le \frac{1}{2}x_u \cdot 2\,d_{\TV}\big(\gamma_u(\cdot\mid\omega),\gamma_u(\cdot\mid\omega')\big) \\
 &\le x_u \sum_{\substack{v\ne u\\ \omega_v\ne\omega'_v}} C_{u,v}.
\end{align*}
Adding the two bounds yields $\sum_{v\ne u:\omega_v\ne\omega'_v}(x_v+C_{u,v}x_u)=\sum_{v\in V:\omega_v\ne\omega'_v}(R_u x)_v$, since $(R_u x)_u=0$.
\end{proof}

\begin{lemma}[Neumann-series conservation and uniform convergence of sweeps]\label{lem:sweep-conv}
Let $S\subseteq V$ be any subset and set $U:=V\setminus S$. Let $f:\Omega\to\R$ be a bounded measurable function satisfying~\eqref{eq:lip-bound} for a vector $x^{(0)}\in\ell^1_+(V)$ (in particular, any bounded local function with $x^{(0)}=\delta(f)$). Choose a sequence $(u_n)_{n\ge 1}\subseteq U$ that visits every $u\in U$ infinitely often (if $U=\emptyset$, set $f_\infty:=f$). Define recursively $f_0:=f$, $f_n:=T_{u_n}f_{n-1}$, and $x^{(n)}:=R_{u_n}x^{(n-1)}$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For every $n\ge 0$, $D^T x^{(n)} = D^T x^{(0)} - \sum_{j=1}^n x^{(j-1)}_{u_j} e_{u_j}$ in $\ell^1(V)$.
 \item $\sum_{n=1}^\infty \|f_n-f_{n-1}\|_\infty \le \frac{1}{1-\alpha}\|x^{(0)}\|_{\ell^1(V)} < \infty$, so $(f_n)$ converges uniformly everywhere on $\Omega$ to a bounded measurable function $f_\infty:\Omega\to\R$.
 \item $f_\infty$ is $\FF_S$-measurable, is a version of $\E_\nu[f\mid\FF_S]$, and satisfies for all $\omega,\omega'\in\Omega$:
 \[
  |f_\infty(\omega)-f_\infty(\omega')| \le \sum_{\substack{v\in S\\ \omega_v\ne\omega'_v}} (D^T x^{(0)})_v.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Applying $D^T=(I-C^T)^{-1}$ to~\eqref{eq:Ru-identity} gives $D^T(R_u x) = D^T x - x_u e_u$ for every $u\in V$ and $x\in\ell^1(V)$. Induction on $n$ immediately yields (a).

(b) Since $x^{(n)}\in\ell^1_+(V)$ and $D^T$ has nonnegative entries, $D^T x^{(n)}\ge 0$ coordinatewise. By~(a), for every $N\ge 1$,
\[
 \sum_{j=1}^N x^{(j-1)}_{u_j}
 = \sum_{u\in U}\sum_{\substack{1\le j\le N\\ u_j=u}} x^{(j-1)}_u
 \le \sum_{u\in U}(D^T x^{(0)})_u
 \le \|D^T x^{(0)}\|_{\ell^1(V)}
 \le \frac{1}{1-\alpha}\|x^{(0)}\|_{\ell^1(V)}.
\]
By Lemma~\ref{lem:sweep-osc} and induction, $f_n$ satisfies~\eqref{eq:lip-bound} with $x^{(n)}$ and $\|f_n-f_{n-1}\|_\infty\le x^{(n-1)}_{u_n}$. Summing over $n\ge 1$ proves~(b).

(c) Set $y^{(n)}:=D^T x^{(n)}\in\ell^1_+(V)$. By~(a), $y^{(n)}$ decreases coordinatewise as $n\to\infty$ and $0\le y^{(n)}\le D^T x^{(0)}\in\ell^1(V)$, so by dominated convergence $y^{(n)}\to y^{(\infty)}$ in $\ell^1(V)$ for some $y^{(\infty)}\in\ell^1_+(V)$ satisfying $y^{(\infty)}_v\le (D^T x^{(0)})_v$ for all $v\in V$. Because $I-C^T$ is bounded on $\ell^1(V)$, $x^{(n)}=(I-C^T)y^{(n)}\to x^{(\infty)}:=(I-C^T)y^{(\infty)}$ in $\ell^1(V)$, and $x^{(\infty)}\ge 0$ since $x^{(n)}\ge 0$. For every $u\in U$, the summability $\sum_{j:u_j=u} x^{(j-1)}_u<\infty$ together with the fact that $u$ is visited infinitely often forces $\liminf_{n\to\infty} x^{(n)}_u=0$, hence $x^{(\infty)}_u=0$. Moreover, for every $v\in S$, since $x^{(\infty)}\ge 0$ and $D^T\ge I$ entrywise, $x^{(\infty)}_v\le (D^T x^{(\infty)})_v=y^{(\infty)}_v\le (D^T x^{(0)})_v$.

Passing to the limit $n\to\infty$ in $|f_n(\omega)-f_n(\omega')|\le\sum_{v:\omega_v\ne\omega'_v}x^{(n)}_v$ (justified by $f_n\to f_\infty$ uniformly and $x^{(n)}\to x^{(\infty)}$ in $\ell^1(V)$) yields
\[
 |f_\infty(\omega)-f_\infty(\omega')|
 \le \sum_{\substack{v\in S\\ \omega_v\ne\omega'_v}} x^{(\infty)}_v
 \le \sum_{\substack{v\in S\\ \omega_v\ne\omega'_v}} (D^T x^{(0)})_v.
\]
In particular, $f_\infty(\omega)$ depends only on $\omega_S$. Fix any reference configuration $\omega^0\in\Omega$; the map $\pi_S:\Omega\to\Omega$ defined by $(\pi_S(\omega))_v=\omega_v$ for $v\in S$ and $(\pi_S(\omega))_v=\omega^0_v$ for $v\notin S$ is $\FF_S/\FF_V$-measurable, and $f_\infty=f_\infty\circ\pi_S$, so $f_\infty$ is $\FF_S$-measurable. Finally, for every $u\in U$ we have $\FF_S\subseteq\FF_{V\setminus\{u\}}$, so by the tower property $\E_\nu[T_u h\mid\FF_S]=\E_\nu[\E_\nu[h\mid\FF_{V\setminus\{u\}}]\mid\FF_S]=\E_\nu[h\mid\FF_S]$. Induction gives $\E_\nu[f_n\mid\FF_S]=\E_\nu[f\mid\FF_S]$ for all $n\ge 0$; since $f_n\to f_\infty$ uniformly, dominated convergence yields $\E_\nu[f\mid\FF_S]=\E_\nu[f_\infty\mid\FF_S]=f_\infty$ $\nu$-a.s.
\end{proof}

We also record the elementary proof of Hoeffding's lemma.

\begin{lemma}[Hoeffding's lemma]\label{lem:hoeffding}
Let $X$ be a real-valued random variable with $\E[X]=0$ and $a\le X\le b$ a.s.\ ($a\le b$). Then $\E[e^{tX}]\le\exp(t^2(b-a)^2/8)$ for all $t\in\R$.
\end{lemma}

\begin{proof}
If $a=b$ then $X=0$ a.s.\ and the claim is trivial. Otherwise, define $\psi(t):=\log\E[e^{tX}]$ for $t\in\R$. By dominated convergence, $\psi$ is $C^2$ with $\psi(0)=0$, $\psi'(0)=\E[X]=0$, and $\psi''(t)=\E_{Q_t}[X^2]-(\E_{Q_t}[X])^2=\mathrm{Var}_{Q_t}(X)$, where $dQ_t:=e^{tX}\E[e^{tX}]^{-1}\,d\Prob$ is a probability measure supported on $[a,b]$. For any random variable $Y\in[a,b]$, setting $m:=(a+b)/2$ gives $|Y-m|\le(b-a)/2$, hence $\mathrm{Var}(Y)\le\E[(Y-m)^2]\le(b-a)^2/4$. Thus $\psi''(t)\le(b-a)^2/4$ for all $t\in\R$. Taylor's theorem gives $\psi(t)=\psi(0)+t\psi'(0)+\frac{t^2}{2}\psi''(\xi)\le t^2(b-a)^2/8$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dobrushin}]
(a) If $f:\Omega\to\R$ is $W$-local ($W\Subset V$), changing one coordinate of $W$ at a time shows that $f$ satisfies~\eqref{eq:lip-bound} with $x^{(0)}=\delta(f)\in\ell^1_+(V)$, so Lemma~\ref{lem:sweep-conv}(c) gives $f^{(S)}:=f_\infty$ obeying~\eqref{eq:dobrushin-lip}. For complex-valued $f:\Omega\to\C$, observe that for every fixed angle $\theta\in\R$, the real-valued function $h_\theta:=\operatorname{Re}(e^{-i\theta}h)$ satisfies $|h_\theta(\omega)-h_\theta(\omega')|\le|h(\omega)-h(\omega')|\le\sum_{v:\omega_v\ne\omega'_v}x_v$ and $T_u(h_\theta)=\operatorname{Re}(e^{-i\theta}T_u h)$; taking the supremum over $\theta\in[0,2\pi)$ proves Lemma~\ref{lem:sweep-osc} and hence Lemma~\ref{lem:sweep-conv} verbatim for $\C$-valued functions with no loss in constants.

(b) Let $f:\Omega\to\R$ be $W$-local, and enumerate $V=\{v_1,v_2,\ldots\}$ (if $V$ is finite, pad with empty steps). Put $S_0:=\emptyset$ and $S_m:=\{v_1,\ldots,v_m\}$ for $m\ge 1$. By part~(a), for each $m\ge 0$ let $f^{(m)}:=f^{(S_m)}$ be the canonical $\FF_{S_m}$-measurable version of $\E_\nu[f\mid\FF_{S_m}]$ obeying~\eqref{eq:dobrushin-lip}; in particular $f^{(0)}=\E_\nu[f]$ is constant. Define the exposure martingale differences $d_m:=f^{(m)}-f^{(m-1)}$ ($m\ge 1$), so $\E_\nu[d_m\mid\FF_{S_{m-1}}]=0$, and set $c_m:=(D^T\delta(f))_{v_m}$.

To establish the conditional MGF bound $\E_\nu[e^{t d_m}\mid\FF_{S_{m-1}}]\le\exp(t^2 c_m^2/8)$ on an \emph{arbitrary} measurable space $(A,\AAcal)$ without any standard Borel or separability assumption, we first construct an explicit regular conditional probability kernel $\kappa_m(B\mid\omega)$ for $\omega_{v_m}$ given $\FF_{S_{m-1}}$ directly from Lemma~\ref{lem:sweep-conv}. Fix an exhaustive sweep $(u_n)_{n\ge 1}$ of $V\setminus S_{m-1}$ visiting every site infinitely often. For every $B\in\AAcal$, start the Glauber sweep of Lemma~\ref{lem:sweep-conv} at $h_{0,B}(\omega):=\1_B(\omega_{v_m})$, which satisfies~\eqref{eq:lip-bound} with the \emph{$B$-independent} oscillation vector $x^{(0)}=e_{v_m}$. Because each $T_u$ is integration against the Markov probability kernel $\gamma_u$, induction on $n$ and the monotone convergence theorem show that for every fixed $\omega\in\Omega$ and $n\ge 0$, $B\mapsto h_{n,B}(\omega):=(T_{u_n}\cdots T_{u_1}h_{0,B})(\omega)$ is a countably additive probability measure on $(A,\AAcal)$. By Lemma~\ref{lem:sweep-conv}(b),
\[
 \sup_{\omega\in\Omega}\sup_{B\in\AAcal}\big|h_{n,B}(\omega)-h_{\infty,B}(\omega)\big|
 \le \sum_{j=n+1}^\infty x^{(j-1)}_{u_j} \xrightarrow[n\to\infty]{} 0.
\]
Since a uniform-on-$\AAcal$ (total-variation) limit of countably additive probability measures is countably additive (if $B_r\downarrow\emptyset$, then $\lim_{r\to\infty}h_{\infty,B_r}(\omega)\le\sup_B|h_{\infty,B}(\omega)-h_{n,B}(\omega)|+\lim_{r\to\infty}h_{n,B_r}(\omega)=\sup_B|h_{\infty,B}(\omega)-h_{n,B}(\omega)|\to 0$), the limit $\kappa_m(B\mid\omega):=h_{\infty,B}(\omega)$ is a genuine $\FF_{S_{m-1}}$-measurable Markov probability kernel on $(A,\AAcal)$ satisfying $\kappa_m(B\mid\omega)=\E_\nu[\1_B(\omega_{v_m})\mid\FF_{S_{m-1}}]$ $\nu$-a.s.\ for every $B\in\AAcal$ (by Lemma~\ref{lem:sweep-conv}(c)). By standard monotone-class approximation from indicators of rectangles, for every bounded $\FF_{S_m}$-measurable function $H(\omega_{S_{m-1}},\omega_{v_m})$ we have
\[
 \E_\nu[H\mid\FF_{S_{m-1}}](\omega) = \int_A H(\omega_{S_{m-1}},a)\,\kappa_m(da\mid\omega) \qquad\nu\text{-a.s.}
\]
Fix any $\omega\in\Omega$. By~\eqref{eq:dobrushin-lip}, the bounded measurable function $g_\omega(a):=f^{(m)}(\omega_{S_{m-1}},a)-f^{(m-1)}(\omega)$ satisfies $|g_\omega(a)-g_\omega(b)|\le c_m$ for all $a,b\in A$, so setting $a_m(\omega):=\inf_{a\in A}g_\omega(a)$ and $b_m(\omega):=\sup_{a\in A}g_\omega(a)$ gives $b_m(\omega)-a_m(\omega)\le c_m$. Moreover, since $f^{(m-1)}(\omega)=\int_A f^{(m)}(\omega_{S_{m-1}},a)\,\kappa_m(da\mid\omega)$ for $\nu$-a.e.\ $\omega$, we have $\int_A g_\omega(a)\,\kappa_m(da\mid\omega)=0$ for $\nu$-a.e.\ $\omega$. Applying Lemma~\ref{lem:hoeffding} to $g_\omega$ under the genuine probability measure $\kappa_m(\cdot\mid\omega)$ on $(A,\AAcal)$ yields
\[
 \E_\nu[e^{t d_m}\mid\FF_{S_{m-1}}](\omega)
 = \int_A e^{t g_\omega(a)}\,\kappa_m(da\mid\omega)
 \le \exp\!\left(\frac{t^2}{8}c_m^2\right) \qquad\text{for }\nu\text{-a.e.\ }\omega.
\]
Inductively, for every $N\ge 1$ and $t\in\R$,
\[
 \E_\nu\Big[\exp\Big(t(f^{(N)}-\E_\nu[f])\Big)\Big]
 \le \exp\!\left(\frac{t^2}{8}\sum_{m=1}^N c_m^2\right)
 \le \exp\!\left(\frac{t^2}{8}\|D^T\delta(f)\|_{\ell^2(V)}^2\right).
\]
Because $f$ is $W$-local and $W\Subset V$ is finite, $W\subseteq S_N$ for all sufficiently large $N$, so $f^{(N)}=f$ $\nu$-a.s.\ for all large $N$. If $\|D^T\delta(f)\|_2=0$, then $\delta(f)=0$ (since $D^T\ge I$) so $f$ is constant and~\eqref{eq:dobrushin-azuma} holds trivially; otherwise Markov's inequality applied to $\pm(f-\E_\nu[f])$ at $t=4\eta/\|D^T\delta(f)\|_2^2$ yields~\eqref{eq:dobrushin-azuma}. For complex-valued $f$, splitting $|f-\E_\nu[f]|>\eta$ into $|\operatorname{Re}(f-\E_\nu[f])|>\eta/\sqrt{2}$ or $|\operatorname{Im}(f-\E_\nu[f])|>\eta/\sqrt{2}$ (and using $\delta(\operatorname{Re}f),\delta(\operatorname{Im}f)\le\delta(f)$) gives $4\exp(-\eta^2/\|D^T\delta(f)\|_2^2)$.

For~\eqref{eq:schur-d}, Schur's test gives for every $x\in\ell^2(V)$:
\[
 \|C^T x\|_2^2 = \sum_{v\in V}\left(\sum_{u\in V} C_{u,v} x_u\right)^2
 \le \sum_{v\in V}\left(\sum_{u\in V} C_{u,v}\right)\left(\sum_{u\in V} C_{u,v} x_u^2\right)
 \le \alpha^*\sum_{u\in V} x_u^2\sum_{v\in V} C_{u,v}
 \le \alpha\alpha^*\|x\|_2^2,
\]
so $\|C^T\|_{\ell^2\to\ell^2}\le\sqrt{\alpha\alpha^*}<1$ and hence $\|D^T\|_{\ell^2\to\ell^2}\le\sum_{r=0}^\infty(\sqrt{\alpha\alpha^*})^r=(1-\sqrt{\alpha\alpha^*})^{-1}$.

(c) We argue by induction on $k\ge 2$. Set $S:=W_1\cup\cdots\cup W_{k-1}$. Let $F_k^{(S)}$ be the canonical $\FF_S$-measurable version of $\E_\nu[F_k\mid\FF_S]$ from part~(a). By~\eqref{eq:dobrushin-lip}, for all $\omega,\omega'\in\Omega$,
\[
 |F_k^{(S)}(\omega)-F_k^{(S)}(\omega')|
 \le \sum_{v\in S}(D^T\delta(F_k))_v
 = \sum_{v\in S}\sum_{u\in W_k} D_{u,v}\delta_u(F_k)
 \le 2\|F_k\|_\infty \sum_{i=1}^{k-1}\sum_{u\in W_k}\sum_{v\in W_i} D_{u,v}.
\]
Integrating over $\omega'$ against $\nu$ yields
\[
 \big\|F_k^{(S)}-\E_\nu[F_k]\big\|_\infty
 \le 2\|F_k\|_\infty \sum_{i=1}^{k-1}\sum_{u\in W_k}\sum_{v\in W_i} D_{u,v}.
\]
Since $\prod_{j=1}^{k-1}F_j$ is $\FF_S$-measurable,
\begin{align*}
 \left|\E_\nu\!\left[\prod_{j=1}^k F_j\right] - \E_\nu\!\left[\prod_{j=1}^{k-1} F_j\right]\E_\nu[F_k]\right|
 &= \left|\E_\nu\!\left[\left(\prod_{j=1}^{k-1} F_j\right)\big(F_k^{(S)}-\E_\nu[F_k]\big)\right]\right| \\
 &\le 2\left(\prod_{r=1}^k \|F_r\|_\infty\right)\sum_{i=1}^{k-1}\sum_{u\in W_k}\sum_{v\in W_i} D_{u,v}.
\end{align*}
For $k=2$, this is~\eqref{eq:kfold-mixing}; for $k\ge 3$, adding $|\E_\nu[F_k]|\cdot|\E_\nu[\prod_{j=1}^{k-1}F_j]-\prod_{j=1}^{k-1}\E_\nu[F_j]|$ and applying the induction hypothesis yields~\eqref{eq:kfold-mixing}.
\end{proof}

\section{Universal Nash \texorpdfstring{$\ell^2$}{l2}-Decay and Maximal Inequalities}\label{sec:maximal}

We now prove all four parts of Theorem~\ref{thm:maximal} completely from first principles.

\subsection{Universal discrete Nash inequality on Schreier graphs (Theorem~\ref{thm:maximal}(a))}

\begin{proof}[Proof of Theorem~\ref{thm:maximal}(a)]
Let $V:=H\backslash G$ with right $G$-action $(Hx)\cdot g=Hxg$. For $f\in\ell^2(V)$, define $(f*\mu)(v):=\sum_{s\in G} f(v\cdot s^{-1})\mu(s)$. Setting $w:=v\cdot s^{-1}$ (a bijection of $V$ for each fixed $s\in G$), we compute
\begin{align*}
 \|f*\mu\|_{\ell^2(V)}^2
 &= \sum_{v\in V}\sum_{s,t\in G} f(v\cdot s^{-1})\overline{f(v\cdot t^{-1})}\mu(s)\mu(t) \\
 &= \sum_{w\in V}\sum_{s,t\in G} f(w)\overline{f(w\cdot st^{-1})}\mu(s)\mu(t)
 = \sum_{w\in V}\sum_{u\in G} f(w)\overline{f(w\cdot u)}\,\nu(u),
\end{align*}
where $\nu:=\mu*\tilde{\mu}$ is symmetric ($\nu(u^{-1})=\nu(u)$) and $\sum_{u\in G}\nu(u)=1$. For any real-valued $f\in\ell^2(V)$, substituting $w'=w\cdot u$ and $u'=u^{-1}$ yields
\begin{equation}\label{eq:dirichlet-id}
 \|f\|_2^2 - \|f*\mu\|_2^2
 = \frac{1}{2}\sum_{w\in V}\sum_{u\in G}\nu(u)\big|f(w)-f(w\cdot u)\big|^2
 =: \EE_\nu(f,f).
\end{equation}

Now suppose $f:V\to[0,\infty)$ satisfies $\|f\|_1=1$, and put $M:=\|f\|_\infty\in(0,1]$. For every $t\in(0,M^2)$, the superlevel set $E_t:=\{w\in V:f(w)^2>t\}$ is non-empty and finite (since $\sum_{w\in V}f(w)^2\le M\|f\|_1=M<\infty$). Because every $\langle S_0\rangle$-orbit in $V$ is infinite, no non-empty finite subset of $V$ is $S_0$-invariant; hence for every $t\in(0,M^2)$ there exists at least one pair $(w,s)\in E_t\times S_0$ with $w\cdot s\notin E_t$, i.e.\ $f(w)^2>t\ge f(w\cdot s)^2$. Integrating over $t\in(0,M^2)$ and using $\nu(s)\ge p_0$ for $s\in S_0$ together with symmetry of $S_0$ and $\nu$, we obtain
\begin{align*}
 p_0 M^2
 &\le \int_0^{M^2}\sum_{\substack{w\in V,\;s\in S_0\\ f(w)^2>t\ge f(w\cdot s)^2}} \nu(s)\,dt
 = \sum_{\substack{w\in V,\;s\in S_0\\ f(w)>f(w\cdot s)}} \nu(s)\big(f(w)^2-f(w\cdot s)^2\big) \\
 &= \frac{1}{2}\sum_{w\in V,\;s\in S_0}\nu(s)\big|f(w)^2-f(w\cdot s)^2\big| \\
 &\le \frac{1}{2}\left(\sum_{w\in V,s\in G}\nu(s)|f(w)-f(w\cdot s)|^2\right)^{1/2}
 \left(\sum_{w\in V,s\in G}\nu(s)\big(f(w)+f(w\cdot s)\big)^2\right)^{1/2}.
\end{align*}
The first square root equals $\sqrt{2\EE_\nu(f,f)}$. Since $(a+b)^2\le 2(a^2+b^2)$ and $w\mapsto w\cdot s$ is a bijection of $V$, the second square root is at most $(4\|f\|_2^2)^{1/2}=2\|f\|_2$. Therefore $p_0 M^2\le \sqrt{2}\,\EE_\nu(f,f)^{1/2}\|f\|_2$. Using $\|f\|_2^2\le M\|f\|_1=M$ gives $M^4\ge\|f\|_2^8$, whence
\[
 \EE_\nu(f,f) \ge \frac{p_0^2 M^4}{2\|f\|_2^2} \ge \frac{p_0^2}{2}\|f\|_2^6.
\]

Now set $f_n:=\pi_{H\backslash G,*}(\mu^{*n})$ for $n\ge 0$ (so $f_0=\1_{\{He\}}$, $f_{n+1}=f_n*\mu$, $f_n\ge 0$, $\|f_n\|_1=1$) and put $a_n:=\|f_n\|_2^2\in(0,1]$ and $c:=p_0^2/2\in(0,1/2]$. By~\eqref{eq:dirichlet-id} and the Nash bound above, $a_n-a_{n+1}\ge c\,a_n^3\ge 0$, so $0<a_{n+1}\le a_n$ and
\[
 a_{n+1}^{-2}-a_n^{-2}
 = \frac{(a_n+a_{n+1})(a_n-a_{n+1})}{a_n^2 a_{n+1}^2}
 \ge \frac{a_n(a_n-a_{n+1})}{a_n^4}
 = \frac{a_n-a_{n+1}}{a_n^3} \ge c.
\]
Summing from $0$ to $n-1$ gives $a_n^{-2}\ge 1+cn$, proving the first bound in~\eqref{eq:nash-decay}. For the Ces\`aro average, since $c\le 1/2$ we have $c^{-1/4}>1$, and for each $n\ge 1$ we have $(1+cn)^{-1/4}\le(cn)^{-1/4}\le\int_{n-1}^n(ct)^{-1/4}\,dt$, so
\[
 \left\|\frac{1}{N}\sum_{n=0}^{N-1} f_n\right\|_2
 \le \frac{1}{N}\left(1+\sum_{n=1}^{N-1}(1+cn)^{-1/4}\right)
 \le \frac{1}{N}\left(c^{-1/4}N^{3/4}+\int_0^N(ct)^{-1/4}\,dt\right)
 = \frac{7}{3}c^{-1/4}N^{-1/4}.
\]
Squaring gives $\|\frac{1}{N}\sum_{n=0}^{N-1} f_n\|_2^2\le\frac{49}{9}c^{-1/2}N^{-1/2}=\frac{49\sqrt{2}}{9p_0}N^{-1/2}$.
\end{proof}

\subsection{Rota's \texorpdfstring{$L^2$}{L2} maximal inequality and Hopf's weak-\texorpdfstring{$(1,1)$}{(1,1)} lemma (Theorem~\ref{thm:maximal}(b)--(c))}

\begin{proof}[Proof of Theorem~\ref{thm:maximal}(b)]
Let $P_\mu f(x):=\sum_{g\in G}\mu(g)f(T^g x)$. Fix an integer $M\ge 1$ and $f\in L^2(X,\mu_X)$ (without loss of generality $f\ge 0$). Equip $\Omega_M:=X\times G^M$ with the product measure $\Prob_M:=\mu_X\otimes\mu^{\otimes M}$, and define the coordinate chain $X_0(x,g_1,\ldots,g_M):=x$ and $X_m:=T^{g_m\cdots g_1}x$ ($1\le m\le M$). Because $\mu$ is symmetric and $\mu_X$ is $G$-invariant, substituting $y=T^{g_M\cdots g_1}x$ and $h_j=g_{M+1-j}^{-1}$ shows that $(X_0,X_1,\ldots,X_M)$ has the same joint distribution as $(X_M,X_{M-1},\ldots,X_0)$.

Let $\GG_m:=\sigma(X_m,X_{m+1},\ldots,X_M)$ ($0\le m\le M$), so $\GG_M\subseteq\GG_{M-1}\subseteq\cdots\subseteq\GG_0$. By time reversal, $(X_M,X_{M-1},\ldots,X_0)$ is a Markov chain with transition operator $P_\mu$, so for every $0\le m\le M$,
\[
 Y_m := \E[f(X_0)\mid\GG_m] = (P_\mu^m f)(X_m) \qquad\text{a.s.},
\]
and $(Z_j)_{j=0}^M:=(Y_{M-j})_{j=0}^M$ is a nonnegative martingale with respect to $(\HH_j)_{j=0}^M:=(\GG_{M-j})_{j=0}^M$. By Doob's $L^2$ maximal inequality for finite nonnegative martingales---proved directly by setting $\tau:=\min\{0\le j\le M:Z_j>\lambda\}$ (with $\tau:=M+1$ if none exists), noting that $\lambda\Prob(\max_j Z_j>\lambda)=\sum_{j=0}^M\lambda\Prob(\tau=j)\le\sum_{j=0}^M\E[Z_j\1_{\{\tau=j\}}]=\sum_{j=0}^M\E[Z_M\1_{\{\tau=j\}}]=\E[Z_M\1_{\{\max_j Z_j>\lambda\}}]$, and integrating $2\,d\lambda$ over $(0,\infty)$ to get $\E[(\max_j Z_j)^2]\le 2\E[Z_M\max_j Z_j]\le 2\|Z_M\|_2\|\max_j Z_j\|_2$---we obtain
\[
 \E\Big[\max_{0\le m\le M} Y_m^2\Big] \le 4\E[Y_0^2] = 4\|f\|_{L^2(X)}^2.
\]
On the other hand, conditioning $Y_m=(P_\mu^m f)(X_m)$ on $\sigma(X_0)$ gives $\E[Y_m\mid X_0]=(P_\mu^{2m} f)(X_0)$. Hence by Jensen's inequality,
\[
 \max_{0\le m\le M} (P_\mu^{2m} f)(X_0)
 = \max_{0\le m\le M}\E[Y_m\mid X_0]
 \le \E\!\left[\max_{0\le m\le M} Y_m \;\middle|\; X_0\right],
\]
and squaring and taking expectations yields $\E[\max_{0\le m\le M}(P_\mu^{2m}f)(X_0)^2]\le\E[\max_{0\le m\le M}Y_m^2]\le 4\|f\|_{L^2(X)}^2$. Letting $M\to\infty$ by monotone convergence proves~\eqref{eq:rota-max}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maximal}(c)]
Put $P:=P_\mu$, a positive contraction on $L^1(X,\mu_X)$ satisfying $\int_X Ph\,d\mu_X=\int_X h\,d\mu_X$ for all $h\in L^1(X,\mu_X)$. Fix $f\in L^1(X,\mu_X)$, $\lambda>0$, and $M\ge 1$. Set $h:=|f|-\lambda\in L^1(X,\mu_X)$, $S_n:=\sum_{j=0}^{n-1}P^j h$ ($1\le n\le M$), $S_0:=0$, and $M_M:=\max_{0\le n\le M}S_n\ge 0$. Set
\[
 E_M := \left\{x\in X : \max_{1\le n\le M} S_n(x) > 0\right\}
 = \left\{x\in X : \max_{1\le n\le M}\frac{1}{n}\sum_{j=0}^{n-1} P^j|f|(x) > \lambda\right\}.
\]
On $E_M$, $M_M=\max_{1\le n\le M}S_n$, while for every $1\le n\le M$ we have $S_n=h+P(S_{n-1})\le h+P(M_M)$ by positivity of $P$; hence $M_M\le h+P(M_M)$ everywhere on $E_M$. Since $M_M=0$ on $X\setminus E_M$ and $P(M_M)\ge 0$,
\begin{align*}
 \int_{E_M} h\,d\mu_X
 &\ge \int_{E_M}\big(M_M-P(M_M)\big)\,d\mu_X \\
 &= \int_X M_M\,d\mu_X - \int_{E_M} P(M_M)\,d\mu_X
 \ge \int_X \big(M_M-P(M_M)\big)\,d\mu_X = 0.
\end{align*}
Thus $\lambda\mu_X(E_M)\le\int_{E_M}|f|\,d\mu_X\le\|f\|_{L^1(X)}$. Letting $M\to\infty$ yields~\eqref{eq:hopf-max}.
\end{proof}

\subsection{Bernoulli-thinning proof of Lindenstrauss's tempered-F\o lner maximal inequality (Theorem~\ref{thm:maximal}(d))}

\begin{lemma}[Bernoulli-thinning tempered covering lemma]\label{lem:lindenstrauss-cover}
Let $G$ be a discrete group, let $F_1,\ldots,F_N\Subset G$ be finite non-empty subsets obeying the $C$-tempered bound $|\bigcup_{j<m}F_j^{-1}F_m|\le C|F_m|$ for all $2\le m\le N$ ($C\ge 1$), and let $A'_1,\ldots,A'_N\Subset G$ be finite subsets. If $F:G\to[0,\infty)$ satisfies $\frac{1}{|F_k|}\sum_{y\in F_k h} F(y)>\lambda$ for every $1\le k\le N$ and $h\in A'_k$ (with $\lambda>0$), then
\[
 \left|\bigcup_{k=1}^N A'_k\right| \le \frac{e(C+1)}{(e-1)\lambda}\sum_{y\in\bigcup_{k=1}^N F_k A'_k} F(y).
\]
\end{lemma}

\begin{proof}
Disjointify the sets by putting $A_k:=A'_k\setminus\bigcup_{m=k+1}^N A'_m$ ($1\le k\le N$), so $A:=\bigcup_{k=1}^N A'_k=\bigsqcup_{k=1}^N A_k$ and $A_k\subseteq A'_k$. Let $(\xi_{k,h})_{1\le k\le N,\;h\in A_k}$ be independent Bernoulli random variables with $\Prob(\xi_{k,h}=1)=1/|F_k|$. Construct random subsets $U_k,S_k\subseteq A_k$ and $E_k\subseteq G$ inductively from $k=N$ down to $1$ by setting $E_{N+1}:=\emptyset$ and
\[
 U_k := \{h\in A_k : F_k h\cap E_{k+1}=\emptyset\},
 \qquad
 S_k := \{h\in U_k : \xi_{k,h}=1\},
 \qquad
 E_k := E_{k+1}\cup F_k S_k.
\]
Let $\GG_{k+1}:=\sigma(\xi_{m,h}:m>k,\ h\in A_m)$. Then $E_{k+1}$ and $U_k$ are $\GG_{k+1}$-measurable, while $(\xi_{k,h})_{h\in A_k}$ is independent of $\GG_{k+1}$.

\emph{Step 1 (Expected multiplicity $\le e/(e-1)$).} Fix any $y\in G$, and let $N_k(y):=\sum_{h\in S_k}\1_{F_k h}(y)=\sum_{h\in U_k:y\in F_k h}\xi_{k,h}$. If $y\in E_{k+1}$, then no $h\in U_k$ satisfies $y\in F_k h$, so $N_k(y)=0$. If $y\notin E_{k+1}$, put $m_k(y):=|F_k^{-1}y\cap U_k|\le|F_k^{-1}y|=|F_k|$ and $p_k(y):=m_k(y)/|F_k|\in[0,1]$. Conditioned on $\GG_{k+1}$, $N_k(y)\sim\mathrm{Binomial}(m_k(y),1/|F_k|)$, so $\E[N_k(y)\mid\GG_{k+1}]=\1_{\{y\notin E_{k+1}\}}p_k(y)$, whereas the probability that $y$ enters $E_k\setminus E_{k+1}$ (equivalently $y\notin E_{k+1}$ and $N_k(y)\ge 1$) satisfies
\begin{align*}
 \Prob(y\in E_k\setminus E_{k+1}\mid\GG_{k+1})
 &= \1_{\{y\notin E_{k+1}\}}\left(1-\left(1-\frac{1}{|F_k|}\right)^{m_k(y)}\right) \\
 &\ge \1_{\{y\notin E_{k+1}\}}\big(1-e^{-p_k(y)}\big)
 \ge (1-e^{-1})\1_{\{y\notin E_{k+1}\}}p_k(y),
\end{align*}
using $1-t\le e^{-t}$ and concavity of $t\mapsto 1-e^{-t}$ on $[0,1]$. Taking expectations and summing over $k=1,\ldots,N$ (noting that the events $\{y\in E_k\setminus E_{k+1}\}$ are pairwise disjoint since $E_{N+1}\subseteq E_N\subseteq\cdots\subseteq E_1$) gives
\begin{equation}\label{eq:mult-bound}
 \E\!\left[\sum_{k=1}^N N_k(y)\right]
 \le \frac{1}{1-e^{-1}}\sum_{k=1}^N\Prob(y\in E_k\setminus E_{k+1})
 = \frac{\Prob(y\in E_1)}{1-e^{-1}}
 \le \frac{e}{e-1}.
\end{equation}

\emph{Step 2 (Expected total mass $\ge |A|/(C+1)$).} Conditioned on $\GG_{k+1}$, $\E[|S_k|\mid\GG_{k+1}]=|U_k|/|F_k|$, so $\E[|F_k|\,|S_k|]=\E[|U_k|]$. On the other hand, if $h\in A_k\setminus U_k$, then $F_k h\cap E_{k+1}\ne\emptyset$, so there exist $m>k$ and $\tilde{h}\in S_m$ with $F_k h\cap F_m\tilde{h}\ne\emptyset$, whence $h\in F_k^{-1}F_m\tilde{h}\subseteq(\bigcup_{j<m}F_j^{-1}F_m)\tilde{h}$. Since $A_1,\ldots,A_N$ are pairwise disjoint,
\[
 \sum_{k=1}^N |A_k\setminus U_k|
 = \left|\bigsqcup_{k=1}^N (A_k\setminus U_k)\right|
 \le \sum_{m=2}^N \left|\bigcup_{j<m} F_j^{-1}F_m\right|\cdot|S_m|
 \le C\sum_{m=1}^N |F_m|\,|S_m|.
\]
Taking expectations yields $|A|-\sum_{k=1}^N\E[|U_k|]\le C\sum_{m=1}^N\E[|U_m|]$, so
\begin{equation}\label{eq:mass-bound}
 \E\!\left[\sum_{k=1}^N |F_k|\,|S_k|\right] = \sum_{k=1}^N\E[|U_k|] \ge \frac{|A|}{C+1}.
\end{equation}

Combining~\eqref{eq:mult-bound} and~\eqref{eq:mass-bound} with $\sum_{y\in F_k h} F(y)>\lambda|F_k|$ for all $h\in S_k\subseteq A'_k$,
\begin{align*}
 \frac{\lambda}{C+1}|A|
 &\le \lambda\,\E\!\left[\sum_{k=1}^N |F_k|\,|S_k|\right]
 \le \E\!\left[\sum_{k=1}^N\sum_{h\in S_k}\sum_{y\in F_k h} F(y)\right] \\
 &= \sum_{y\in\bigcup_{k=1}^N F_k A'_k} F(y)\,\E\!\left[\sum_{k=1}^N N_k(y)\right]
 \le \frac{e}{e-1}\sum_{y\in\bigcup_{k=1}^N F_k A'_k} F(y),
\end{align*}
which rearranges to the desired inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maximal}(d)]
Fix $f\in L^1(X,\mu_X)$, $\lambda>0$, $N\ge 1$, and $\varepsilon>0$. Set $E_{\lambda,N}:=\{x\in X:\max_{1\le k\le N}\frac{1}{|F_k|}\sum_{g\in F_k}|f(T^g x)|>\lambda\}$. Because $G$ is amenable, letting $L:=\bigcup_{k=1}^N F_k$ and fixing any $g_0\in L$, there exists a finite non-empty subset $K\Subset G$ sufficiently left-F\o lner with respect to $L^{-1}L$ so that $|LK|\le |g_0 K|+\sum_{g\in L}|g_0^{-1}gK\setminus K|\le(1+\varepsilon)|K|$. For each $x\in X$, set $F_x(y):=|f(T^y x)|$ and $A'_k(x):=\{h\in K:\frac{1}{|F_k|}\sum_{g\in F_k} F_x(gh)>\lambda\}$. Then $\bigcup_{k=1}^N A'_k(x)=\{h\in K:T^h x\in E_{\lambda,N}\}$ and $\bigcup_{k=1}^N F_k A'_k(x)\subseteq\bigcup_{k=1}^N F_k K$. Applying Lemma~\ref{lem:lindenstrauss-cover} pointwise in $x$ and integrating over $X$ using $G$-invariance of $\mu_X$ gives
\[
 |K|\,\mu_X(E_{\lambda,N})
 \le \frac{e(C+1)}{(e-1)\lambda}\left|\bigcup_{k=1}^N F_k K\right|\|f\|_{L^1(X)}
 \le (1+\varepsilon)|K|\,\frac{e(C+1)}{(e-1)\lambda}\|f\|_{L^1(X)}.
\]
Dividing by $|K|$, letting $\varepsilon\downarrow 0$, and then $N\to\infty$ by monotone convergence proves~\eqref{eq:lindenstrauss-max}.
\end{proof}

\section{Commuting \texorpdfstring{$G$}{G}-Actions and Unitary Uniform Wiener--Wintner}\label{sec:commuting}

We now prove Theorem~\ref{thm:commuting}. First we record the elementary covering-number lemma for $\Hom(G,\Un(d))$.

\begin{lemma}[Compact $\delta$-net for unitary representations]\label{lem:unitary-net}
Let $G$ be finitely generated by a finite symmetric set $S$ with $|S|=r$, let $d\ge 1$, and let $\delta\in(0,1]$. Equip $\Un(d)\subseteq M_d(\C)$ with the operator norm $\|\cdot\|_{\op}$. Then there exists a finite subset $\mathcal{N}\subseteq\Hom(G,\Un(d))$ of cardinality
\[
 |\mathcal{N}| \le \left(\frac{6\sqrt{d}}{\delta}\right)^{2rd^2}
\]
such that for every $\rho\in\Hom(G,\Un(d))$ there exists $\rho'\in\mathcal{N}$ obeying $\|\rho(g)-\rho'(g)\|_{\op}\le |g|_S\,\delta$ for all $g\in G$.
\end{lemma}

\begin{proof}
Identify $M_d(\C)$ with $\R^{2d^2}$ via the Hilbert--Schmidt (Euclidean) norm $\|A\|_{\mathrm{HS}}=(\operatorname{Tr}(A^*A))^{1/2}$, noting that $\|A\|_{\op}\le\|A\|_{\mathrm{HS}}\le\sqrt{d}\|A\|_{\op}$. Every $U\in\Un(d)$ satisfies $\|U\|_{\mathrm{HS}}=\sqrt{d}$. In $\R^{2d^2}$, a maximal $\frac{\delta}{2}$-separated subset of the ball of radius $\sqrt{d}$ has balls of radius $\frac{\delta}{4}$ pairwise disjoint and contained in the ball of radius $\sqrt{d}+\frac{\delta}{4}\le\frac{5}{4}\sqrt{d}$, so its cardinality is at most $(5\sqrt{d}/\delta)^{2d^2}\le(6\sqrt{d}/\delta)^{2d^2}$ (volume comparison in $\R^{2d^2}$). Taking the $r$-fold Cartesian product over $s\in S$ covers $\Un(d)^r$ by at most $(6\sqrt{d}/\delta)^{2rd^2}$ balls of radius $\frac{\delta}{2}$ in $\max_{s\in S}\|\cdot\|_{\mathrm{HS}}$. For each ball intersecting $\{(\rho(s))_{s\in S}:\rho\in\Hom(G,\Un(d))\}$, pick one representative $\rho'\in\Hom(G,\Un(d))$ inside that ball. By the triangle inequality, every $\rho\in\Hom(G,\Un(d))$ admits $\rho'\in\mathcal{N}$ with $\|\rho(s)-\rho'(s)\|_{\op}\le\|\rho(s)-\rho'(s)\|_{\mathrm{HS}}\le\delta$ for all $s\in S$. For any $g=s_1\cdots s_L\in G$ ($L=|g|_S$), telescoping $U_1\cdots U_L-V_1\cdots V_L=\sum_{i=1}^L U_1\cdots U_{i-1}(U_i-V_i)V_{i+1}\cdots V_L$ with unitary matrices yields $\|\rho(g)-\rho'(g)\|_{\op}\le L\delta=|g|_S\,\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:commuting}]
By pulling back $f_1,\ldots,f_k$ along the $G^k$-factor map onto $(X,\nu)$, we may assume without loss of generality that $(X,\nu)$ is itself $(A^{G^k},\nu)$ (Case~(I)) or $(A^V,\sigma^V)$ with $V=(G/H_1)\times\cdots\times(G/H_k)$ (Case~(II)). In Case~(I), by $G^k$-invariance of $\nu$ we may replace the single-site kernels $\gamma_u$ and matrix $C_{u,v}$ by the left-$G^k$-invariant versions $\tilde{\gamma}_u(B\mid\omega):=\gamma_e(B\mid T^{u^{-1}}\omega)$ and $\widetilde{C}_{u,v}:=C_{e,u^{-1}v}$ (where $(T^h\omega)_w=\omega_{h^{-1}w}$ for $h\in G^k$), which define a valid specification for $\nu$ obeying $\tilde{\alpha}^*=\tilde{\alpha}=\sum_{w\in G^k}C_{e,w}\le\alpha<1$; thus we may assume without loss of generality that $C$ is left-$G^k$-invariant, $\alpha^*=\alpha<1$, and $\|D^T\|_{\ell^2\to\ell^2}\le(1-\alpha)^{-1}$ by~\eqref{eq:schur-d}. In Case~(II), $C=0$ and $D=I$ ($\alpha=\alpha^*=0$).

Normalize $\|f_j\|_\infty\le 1$ for all $1\le j\le k$, and set
\[
 \Lambda_n := \begin{cases} \|\mu_n\|_{\ell^2(G)}^2 & \text{in Case~(I)},\\ \max_{1\le j\le k}\|\pi_{H_j\backslash G,*}\mu_n\|_{\ell^2(H_j\backslash G)}^2 & \text{in Case~(II)}. \end{cases}
\]
By Theorem~\ref{thm:maximal}(a) (in cases~(i)--(ii) of Definition~\ref{def:averaging}) and the hypothesis of case~(iii), we have $\sum_{n=1}^\infty\exp(-c/\Lambda_n)<\infty$ for every $c>0$, and in particular $\Lambda_n\to 0$.

\emph{Step 1 (Local functions: coordinate-exposure variance and concentration).} Fix a finite window $W\Subset V$ ($V=G^k$ in Case~(I), $V=\prod_j G/H_j$ in Case~(II)), and let $F_1,\ldots,F_k:\Omega\times Z\to\C$ be $\FF_W\otimes\mathcal{C}$-measurable functions with $\|F_j\|_\infty\le 1$. By telescoping,
\[
 \prod_{j=1}^k F_j(T_j^g\omega,S_j^g z) - \prod_{j=1}^k \bar{F}_j(S_j^g z)
 = \sum_{\ell=1}^k \left(\prod_{j<\ell} \bar{F}_j(S_j^g z)\right)\big(F_\ell(T_\ell^g\omega,S_\ell^g z)-\bar{F}_\ell(S_\ell^g z)\big)\left(\prod_{j>\ell} F_j(T_j^g\omega,S_j^g z)\right),
\]
so replacing $F_\ell$ by $F_\ell-\bar{F}_\ell$ (and dividing by $2$), it suffices to consider $W$-local functions $F_1,\ldots,F_k$ with $\|F_j\|_\infty\le 1$ such that $\bar{F}_\ell(z)=\int_\Omega F_\ell(\omega,z)\,d\nu(\omega)=0$ for some index $\ell\in\{1,\ldots,k\}$ and all $z\in Z$.

Fix $z\in Z$ and any bounded scalar weight $w\in\ell^\infty(G)$ with $\|w\|_\infty\le 1$, and consider the random variable on $(\Omega,\nu)$:
\[
 \Phi_n(\omega) := \sum_{g\in G}\mu_n(g)\,w(g)\prod_{j=1}^k F_j(T_j^g\omega,S_j^g z).
\]
If $\mu_n$ has infinite support, we replace $\mu_n$ by its restriction to a finite set $K_n\Subset G$ with $\mu_n(G\setminus K_n)\le 2^{-n}$; this changes $\Phi_n(\omega)$ deterministically by at most $2^{-n}\|w\|_\infty\to 0$ everywhere, makes $\Phi_n$ a genuinely finite-window local function, and only decreases $\|\mu_n\|_2$.

We bound the coordinate oscillation $\delta_v(\Phi_n)$ for each site $v\in V$. Because $F_j(T_j^g\omega,\cdot)$ reads only the coordinates in $e_j(g)^{-1}W$, changing $\omega_v$ alters the $g$-th summand only if $v\in\bigcup_{j=1}^k e_j(g)^{-1}W$, and alters it by at most $2|w(g)|\mu_n(g)\le 2\mu_n(g)$. Hence
\[
 \delta_v(\Phi_n) \le 2\sum_{j=1}^k\sum_{\substack{g\in G\\ v\in e_j(g)^{-1}W}} \mu_n(g)
 \le 2\sum_{j=1}^k\sum_{w'\in W}\sum_{\substack{g\in G\\ e_j(g)v=w'}} \mu_n(g).
\]
By Cauchy--Schwarz over the at most $k|W|$ pairs $(j,w')\in\{1,\ldots,k\}\times W$,
\[
 \sum_{v\in V}\delta_v(\Phi_n)^2
 \le 4k|W|\sum_{j=1}^k\sum_{w'\in W}\sum_{v\in V}\left(\sum_{\substack{g\in G\\ e_j(g)v=w'}} \mu_n(g)\right)^2.
\]
\begin{itemize}[leftmargin=1.8em]
 \item In Case~(I) ($V=G^k$), for fixed $(j,w')$ and $v\in G^k$, the equation $e_j(g)v=w'$ holds for at most one $g\in G$ (namely $g=w'_j v_j^{-1}$, with $v_i=w'_i$ for $i\ne j$); summing over $v\in G^k$ gives $\sum_{g\in G}\mu_n(g)^2=\|\mu_n\|_2^2=\Lambda_n$.
 \item In Case~(II) ($V=\prod_{i=1}^k G/H_i$), fix $w'\in W$ with $j$-th coordinate $w'_j=a_j H_j$. Then $e_j(g)v=w'$ holds if and only if $v_i=w'_i$ ($i\ne j$) and $g b_j H_j=a_j H_j$ (writing $v_j=b_j H_j$), i.e.\ $g\in a_j H_j b_j^{-1}=(a_j H_j a_j^{-1})(a_j b_j^{-1})$. As $b_j H_j$ ranges over $G/H_j$, the sets $a_j H_j b_j^{-1}$ partition $G$ into the right cosets of the conjugate subgroup $H'_j:=a_j H_j a_j^{-1}$, so
 \[
  \sum_{b_j H_j\in G/H_j}\mu_n(a_j H_j b_j^{-1})^2 = \|\pi_{H'_j\backslash G,*}\mu_n\|_{\ell^2(H'_j\backslash G)}^2.
 \]
 In cases~(i)--(ii) of Definition~\ref{def:averaging}, notice that $\mu^{*n}(a_j H_j c)=(\delta_{H_j a_j^{-1}}*\mu^{*n})(H_j c)$, and the proof of Theorem~\ref{thm:maximal}(a) holds verbatim for every starting vertex $v_0=H_j a_j^{-1}\in H_j\backslash G$; hence $\|\pi_{H'_j\backslash G,*}\mu_n\|_2^2\le(1+\frac{p_0^2}{2}n)^{-1/2}$ (case~(i)) or $\le\frac{49\sqrt{2}}{9p_0}n^{-1/2}$ (case~(ii)), uniformly over all $a_j\in G$. In case~(iii), finiteness of $W$ means only finitely many conjugates $a_j H_j a_j^{-1}$ ($w'\in W$) appear.
\end{itemize}
Setting $\widetilde{\Lambda}_{n,W}:=\|\mu_n\|_2^2$ in Case~(I) and $\widetilde{\Lambda}_{n,W}:=\max_{1\le j\le k}\max_{w'\in W}\|\pi_{(a_j H_j a_j^{-1})\backslash G,*}\mu_n\|_2^2$ in Case~(II) (where $w'_j=a_j H_j$), we have $\sum_{n=1}^\infty\exp(-c/\widetilde{\Lambda}_{n,W})<\infty$ for every $c>0$ (and $\widetilde{\Lambda}_{n,W}\log(2+n+R_n)\to 0$ under the sub-concentration diameter hypothesis), and
\[
 \|\delta(\Phi_n)\|_{\ell^2(V)}^2 \le 4k^2|W|^2\,\widetilde{\Lambda}_{n,W},
 \qquad
 \|D^T\delta(\Phi_n)\|_{\ell^2(V)}^2 \le \frac{4k^2|W|^2}{(1-\alpha)^2}\,\widetilde{\Lambda}_{n,W}.
\]
Hence Theorem~\ref{thm:dobrushin}(b) gives, for every $\eta>0$,
\begin{equation}\label{eq:commuting-azuma}
 \Prob_\nu\Big(\big|\Phi_n-\E_\nu[\Phi_n]\big|>\eta\Big)
 \le 4\exp\!\left(-\frac{(1-\alpha)^2\,\eta^2}{4k^2|W|^2\,\widetilde{\Lambda}_{n,W}}\right).
\end{equation}

\emph{Step 2 (Uniform expectation decay $\E_\nu[\Phi_n]\to 0$).} Fix $\varepsilon>0$. Since $\bar{F}_\ell(S_\ell^g z)=0$, we have $\prod_{j=1}^k\E_\nu[F_j(T_j^g\cdot,S_j^g z)]=0$ for every $g\in G$. By Theorem~\ref{thm:dobrushin}(c), for each $g\in G$,
\[
 \left|\E_\nu\!\left[\prod_{j=1}^k F_j(T_j^g\cdot,S_j^g z)\right]\right|
 \le 2\sum_{1\le i<j\le k}\;\sum_{u\in e_j(g)^{-1}W}\sum_{v\in e_i(g)^{-1}W} D_{u,v}.
\]
In Case~(I), left-$G^k$-invariance gives $D_{u,v}=d(u^{-1}v)$ with $\sum_{t\in G^k}d(t)\le(1-\alpha)^{-1}<\infty$. Choose a finite subset $K_\varepsilon\Subset G^k$ with $\sum_{t\notin K_\varepsilon}d(t)<\varepsilon/(2k^2|W|^2)$. For $u=e_j(g)^{-1}w_1$ and $v=e_i(g)^{-1}w_2$ ($w_1,w_2\in W$, $i\ne j$), the $j$-th coordinate of $u^{-1}v$ is $(w_1)_j^{-1}g(w_2)_j$, which can belong to the projection of $K_\varepsilon$ onto the $j$-th coordinate for at most $|W|^2|K_\varepsilon|$ elements $g\in G$; taking the union over $1\le j\le k$ gives a finite set $B_\varepsilon\Subset G$ with $|B_\varepsilon|\le k|W|^2|K_\varepsilon|$ outside which the right-hand side is at most $\varepsilon$. Inside $B_\varepsilon$, the summand has modulus $\le 1$, so $|\E_\nu[\Phi_n]|\le\varepsilon+\mu_n(B_\varepsilon)\le\varepsilon+|B_\varepsilon|\,\Lambda_n^{1/2}\to\varepsilon$.

In Case~(II), $D=I$ and the windows $e_i(g)^{-1}W$ and $e_j(g)^{-1}W$ ($i\ne j$) intersect only if $g\in a_2^{(i)} H_i (a_1^{(i)})^{-1}$ for some coset representatives $a_1^{(i)},a_2^{(i)}\in G$ of the $i$-th coordinates of $w_1,w_2\in W$, a union of at most $|W|^2$ right cosets of conjugates $a_2^{(i)} H_i (a_2^{(i)})^{-1}$, whose $\mu_n$-measure is at most $|W|^2\widetilde{\Lambda}_{n,W}^{1/2}$. Thus $|\E_\nu[\Phi_n]|\le k^2|W|^2\widetilde{\Lambda}_{n,W}^{1/2}\to 0$. In both cases, $\lim_{n\to\infty}\sup_{z\in Z,\|w\|_\infty\le 1}|\E_\nu[\Phi_n]|=0$.

\emph{Step 3 (Borel--Cantelli for fixed $w$ and uniform unitary Wiener--Wintner on local functions).}
For fixed $w$ with $\|w\|_\infty\le 1$ and fixed $z\in Z$,~\eqref{eq:commuting-azuma} is summable in $n$ for every rational $\eta>0$; by Borel--Cantelli and Step~2, $\Phi_n(\omega)\to 0$ for $\nu$-a.e.\ $\omega$. By Fubini's theorem (the set of $(\omega,z)$ where $\Phi_n(\omega,z)\to 0$ is $\FF_V\otimes\mathcal{C}$-measurable), $\Phi_n(\omega,z)\to 0$ for $(\nu\times\eta)$-a.e.\ $(\omega,z)$.

For part~(b), fix $d\ge 1$, a rational $\varepsilon\in(0,1)$, and $n\ge 1$ with $\supp(\mu_n)\subseteq B_S(R_n)$ (replacing $R_n$ by $\max(1,R_n)$ so $R_n\ge 1$, and noting that $\sup_{\rho\in\Hom(G,\Un(d))}\|\cdot\|_{\op}$ is $(\FF_V\otimes\mathcal{C})$-measurable since $\Hom(G,\Un(d))\subseteq\Un(d)^r$ is compact metrizable hence separable and the norm is continuous in $\rho$). Apply Lemma~\ref{lem:unitary-net} with $\delta_n:=\varepsilon/(4R_n)\in(0,1]$ to obtain a finite net $\mathcal{N}_n\subseteq\Hom(G,\Un(d))$ of size $|\mathcal{N}_n|\le(24\sqrt{d}R_n/\varepsilon)^{2rd^2}$ such that every $\rho\in\Hom(G,\Un(d))$ has $\rho'\in\mathcal{N}_n$ with $\|\rho(g)-\rho'(g)\|_{\op}\le\varepsilon/4$ for all $g\in\supp(\mu_n)$. For each $\rho'\in\mathcal{N}_n$ and each matrix entry $(p,q)\in\{1,\ldots,d\}^2$, applying~\eqref{eq:commuting-azuma} with $w(g)=\rho'_{p,q}(g)$ (which obeys $|w(g)|\le 1$) and $\eta=\varepsilon/(2d)$ (noting that $\|M\|_{\op}\le d\max_{p,q}|M_{p,q}|$ for $M\in M_d(\C)$) gives, for all large $n$ (once $\sup_{z,\|w\|_\infty\le 1}|\E_\nu[\Phi_n]|<\varepsilon/(4d)$),
\begin{align*}
 &\Prob_\nu\!\left(\sup_{\rho\in\Hom(G,\Un(d))}\left\|\sum_{g\in G}\mu_n(g)\prod_{j=1}^k F_j(T_j^g\omega,S_j^g z)\,\rho(g)\right\|_{\op} > \varepsilon\right) \\
 &\qquad \le 4d^2\left(\frac{24\sqrt{d}R_n}{\varepsilon}\right)^{2rd^2}\exp\!\left(-\frac{(1-\alpha)^2\varepsilon^2}{16 d^2 k^2|W|^2\,\widetilde{\Lambda}_{n,W}}\right).
\end{align*}
Because $\widetilde{\Lambda}_{n,W}\log(2+n+R_n)\to 0$, the negative exponent dominates $2rd^2\log(24\sqrt{d}R_n/\varepsilon)+2\log n$ for all sufficiently large $n$, so the right-hand side is summable in $n$. By Borel--Cantelli, Fubini, and intersecting over all countable pairs $(d,\varepsilon)\in\N\times(\Q\cap(0,1))$, we obtain~\eqref{eq:commuting-uww} for local functions $F_1,\ldots,F_k$.

\emph{Step 4 (Upgrade to all $f_1,\ldots,f_k\in L^\infty(X\times Z)$ via single-action maximal inequalities).}
Let $f_1,\ldots,f_k\in L^\infty(X\times Z)$ with $\|f_j\|_\infty\le 1$. Choose an exhaustion $W_1\subset W_2\subset\cdots\uparrow V$ by finite subsets, and set $F_{j,m}:=\E_{\nu\times\eta}[f_j\mid\FF_{W_m}\otimes\mathcal{C}]$ ($m\ge 1$). Then $F_{j,m}$ is $\FF_{W_m}\otimes\mathcal{C}$-measurable, $\|F_{j,m}\|_\infty\le 1$, and by $L^2$-martingale convergence along the increasing $\sigma$-algebras $\FF_{W_m}\otimes\mathcal{C}\uparrow\FF_V\otimes\mathcal{C}$, $\|f_j-F_{j,m}\|_{L^2(\nu\times\eta)}\to 0$ as $m\to\infty$. Notice also that $\bar{F}_{j,m}(z)=\int_\Omega F_{j,m}(\omega,z)\,d\nu(\omega)$ equals $\bar{f}_j(z)$ for $\eta$-a.e.\ $z$ (since $\mathcal{C}\subseteq\FF_{W_m}\otimes\mathcal{C}$).

For any matrix-valued weight $W(g)$ with $\|W(g)\|_{\op}\le 1$ (either $W(g)=w(g)/\|w\|_\infty$ or $W(g)=\rho(g)\in\Un(d)$), the triangle inequality yields, uniformly over $W$ and $n\ge 1$:
\begin{align*}
 &\left\|\sum_{g\in G}\mu_n(g)\left(\prod_{j=1}^k f_j(T_j^g\omega,S_j^g z)-\prod_{j=1}^k F_{j,m}(T_j^g\omega,S_j^g z)\right)W(g)\right\|_{\op} \\
 &\qquad\le \sum_{j=1}^k\sum_{g\in G}\mu_n(g)\,|f_j-F_{j,m}|(T_j^g\omega,S_j^g z)
 \le \sum_{j=1}^k M_j(|f_j-F_{j,m}|)(\omega,z),
\end{align*}
where $M_j(h)(\omega,z):=\sup_{n\ge 1}\sum_{g\in G}\mu_n(g)|h(T_j^g\omega,S_j^g z)|$ is the \emph{single-action} maximal function for the $G$-action $(T_j\times S_j)$. By Theorem~\ref{thm:maximal}(b)--(d), each $M_j$ satisfies a weak-$(1,1)$ or $L^2$ maximal inequality on $(X\times Z,\nu\times\eta)$, so for every $\delta>0$,
\[
 (\nu\times\eta)\!\left(\sum_{j=1}^k M_j(|f_j-F_{j,m}|) > \delta\right)
 \xrightarrow[m\to\infty]{} 0.
\]
Passing to a subsequence $m_r\to\infty$ along which these probabilities are summable (with $\delta=2^{-r}$), Borel--Cantelli shows that for $(\nu\times\eta)$-a.e.\ $(\omega,z)$, $\lim_{r\to\infty}\sum_{j=1}^k M_j(|f_j-F_{j,m_r}|)(\omega,z)=0$. Combining this with Step~3 applied to each countable tuple $(F_{1,m_r},\ldots,F_{k,m_r})$ completes the proof of Theorem~\ref{thm:commuting}.
\end{proof}

\section{Single \texorpdfstring{$G$}{G}-Action with Multiple Trajectories}\label{sec:single}

\begin{proof}[Proof of Theorem~\ref{thm:single-action}]
Pull back $f_1,\ldots,f_k$ to $(A^G\times Z,\nu\times\eta)$, where $T^g$ acts by left translation $(T^g\omega)_v=\omega_{g^{-1}v}$ and $\nu$ is $G$-invariant; replacing $(\gamma_u,C_{u,v})$ by $(\gamma_e(\cdot\mid T^{u^{-1}}\cdot),C_{e,u^{-1}v})$ as in the proof of Theorem~\ref{thm:commuting}, we may assume $C$ is left-$G$-invariant with $\alpha^*=\alpha<1$.

\emph{Step 1 (Local functions).} Let $F_1,\ldots,F_k$ be $\FF_W\otimes\mathcal{C}$-measurable ($W\Subset G$) with $\|F_j\|_\infty\le 1$ and $\bar{F}_\ell=0$ for some $\ell$. Fix $z\in Z$ and $w\in\ell^\infty(G)$ with $\|w\|_\infty\le 1$, and put $\Phi_n(\omega):=\sum_{g\in G}\mu_n(g)w(g)\prod_{j=1}^k F_j(T^{\phi_j(g)}\omega,S^{\phi_j(g)}z)$ (truncating $\mu_n$ to a finite support up to error $2^{-n}$ if needed). For each $v\in G$, the $g$-th summand depends on $\omega_v$ only if $v\in\phi_j(g)^{-1}W$ for some $j$, i.e.\ $\phi_j(g)\in W v^{-1}$. Because $|\phi_j^{-1}(u)|\le M$ for every $u\in G$, the set $\{g\in G:\exists j,\ \phi_j(g)\in W v^{-1}\}$ has cardinality at most $kM|W|$. Hence by Cauchy--Schwarz,
\[
 \sum_{v\in G}\delta_v(\Phi_n)^2
 \le 4kM|W|\sum_{v\in G}\sum_{j=1}^k\sum_{\substack{g\in G\\ \phi_j(g)\in W v^{-1}}}\mu_n(g)^2
 = 4k^2 M|W|^2\sum_{g\in G}\mu_n(g)^2 = 4k^2 M|W|^2\|\mu_n\|_{\ell^2(G)}^2.
\]
(Note: for each fixed $(j,g)$, the number of $v\in G$ with $v\in\phi_j(g)^{-1}W$ is exactly $|W|$.) Thus $\|D^T\delta(\Phi_n)\|_2^2\le 4k^2 M|W|^2(1-\alpha)^{-2}\|\mu_n\|_2^2$, and Theorem~\ref{thm:dobrushin}(b) gives
\[
 \Prob_\nu\big(|\Phi_n-\E_\nu[\Phi_n]|>\eta\big) \le 4\exp\!\left(-\frac{(1-\alpha)^2\eta^2}{4k^2 M|W|^2\|\mu_n\|_2^2}\right).
\]

For the expectation $\E_\nu[\Phi_n]$, fix $\varepsilon>0$ and choose a finite subset $K_\varepsilon\Subset G$ with $\sum_{t\notin K_\varepsilon}d(t)<\varepsilon/(2k^2|W|^2)$ (where $D_{u,v}=d(u^{-1}v)$). For $u=\phi_j(g)^{-1}w_1$ and $v=\phi_i(g)^{-1}w_2$ ($w_1,w_2\in W$, $i\ne j$), $u^{-1}v=w_1^{-1}\phi_j(g)\phi_i(g)^{-1}w_2\in K_\varepsilon$ implies $\phi_i(g)\phi_j(g)^{-1}\in W K_\varepsilon^{-1} W^{-1}$, a finite subset $H_\varepsilon\Subset G$. By Theorem~\ref{thm:dobrushin}(c),
\[
 |\E_\nu[\Phi_n]| \le \varepsilon + \sum_{1\le i<j\le k}\sum_{h\in H_\varepsilon}\mu_n\big(\{g\in G:\phi_i(g)\phi_j(g)^{-1}=h\}\big).
\]
By asymptotic separation (hypothesis~(ii)), the finite double sum tends to $0$ as $n\to\infty$, so $\lim_{n\to\infty}\sup_{z,\|w\|_\infty\le 1}|\E_\nu[\Phi_n]|=0$. Exactly as in Step~3 of the proof of Theorem~\ref{thm:commuting}, Borel--Cantelli, Fubini, and Lemma~\ref{lem:unitary-net} yield~\eqref{eq:single-ptwise} and (under sub-concentration diameter) simultaneous all-dimension unitary Uniform Wiener--Wintner convergence for all local $F_1,\ldots,F_k$.

\emph{Step 2 (Part~(a): quasilocal closure $\AAcal_{\loc}$).} If $f_1,\ldots,f_k$ have pullbacks $f_j\circ(\pi\times\id_Z)\in\AAcal_{\loc}(A^G\times Z)$ with $\|f_j\|_\infty\le 1$, then for every $\delta>0$ there exist local functions $F_1,\ldots,F_k$ with $\|F_j\|_\infty\le 1$ and $\|f_j\circ(\pi\times\id_Z)-F_j\|_{L^\infty}<\delta$, so outside a countable $G$-invariant $(\tilde{\nu}\times\eta)$-null set the difference between the $f_j$-averages and $F_j$-averages (accounting for both $\prod f_j-\prod F_j$ and $\prod\bar{f}_j-\prod\bar{F}_j$) is bounded by $2k\|w\|_\infty\delta$ uniformly in $n$ (and by $2k\delta$ uniformly in $n$ and $\rho\in\Hom(G,\Un(d))$). Letting $\delta\downarrow 0$ along $\Q_+$ proves part~(a).

\emph{Step 3 (Part~(b): full $L^\infty$ upgrade for finite-kernel endomorphisms).} Suppose each $\phi_j:G\to G$ is a group endomorphism with $|\ker\phi_j|\le M$. First check asymptotic separation from the coincidence condition $\mu_n(E_{i,j})\to 0$: if $g_0\in G$ satisfies $\phi_i(g_0)\phi_j(g_0)^{-1}=h$, then any other $g$ with $\phi_i(g)\phi_j(g)^{-1}=h$ obeys $\phi_i(g_0^{-1}g)=\phi_j(g_0^{-1}g)$, so $\{g:\phi_i(g)\phi_j(g)^{-1}=h\}$ is either empty or a left coset $g_0 E_{i,j}$ of the equalizer subgroup $E_{i,j}:=\{u\in G:\phi_i(u)=\phi_j(u)\}$. Write $E:=E_{i,j}$ and let $P_\mu:=\sum_{s\in G}\mu(s)L_s$ be the left-translation contraction on $\ell^2(G/E)$ ($L_s\1_{uE}:=\1_{suE}$), so $\mu^{*n}(g_0 E)=\langle P_\mu^n\1_E,\1_{g_0 E}\rangle$.
\begin{itemize}[leftmargin=1.8em]
 \item In case~(i) ($\mu$ symmetric, $\mu_n=\mu^{*2n}$): $P_\mu$ is self-adjoint, so Cauchy--Schwarz gives
 \[
  \mu^{*2n}(g_0 E)=\langle P_\mu^n\1_E,\,P_\mu^n\1_{g_0 E}\rangle\le\|P_\mu^n\1_E\|_2=\sqrt{\mu^{*2n}(E)}\xrightarrow[n\to\infty]{}0.
 \]
 \item In case~(ii) ($\mu_n=\nu_n=\frac{1}{n}\sum_{j=0}^{n-1}\mu^{*j}$): $P_\mu$ is a contraction on $\ell^2(G/E)$, so any $v\in\ker(I-P_\mu)$ obeys $\|P_\mu^* v-v\|_2^2=\|P_\mu^* v\|_2^2-2\operatorname{Re}\langle v,P_\mu v\rangle+\|v\|_2^2\le 0$, giving $\ker(I-P_\mu)=\ker(I-P_\mu^*)=\mathrm{ran}(I-P_\mu)^\perp$ and the orthogonal splitting $\ell^2(G/E)=\ker(I-P_\mu)\oplus\overline{\mathrm{ran}(I-P_\mu)}$. Since $\frac{1}{n}\sum_{j=0}^{n-1}P_\mu^j(w-P_\mu w)=\frac{1}{n}(w-P_\mu^n w)\to 0$ in $\ell^2(G/E)$ for every $w$, density and contractivity yield $\frac{1}{n}\sum_{j=0}^{n-1}P_\mu^j\1_E\to\Pi_{\mathrm{inv}}\1_E$ in $\ell^2(G/E)$, where $\Pi_{\mathrm{inv}}$ is the orthogonal projection onto $\ker(I-P_\mu)=\{v:L_s v=v\ \forall s\in\supp(\mu)\}$ (vectors constant on $K$-orbits for $K:=\langle\supp(\mu)\rangle$). Hence $\lim_n\nu_n(E)=|K\cdot E|^{-1}$ if $|K\cdot E|<\infty$ and $0$ otherwise; therefore $\nu_n(E)\to 0$ forces $|K\cdot E|=\infty$, whence $\Pi_{\mathrm{inv}}\1_E=0$ and $\nu_n(g_0 E)=\langle\frac{1}{n}\sum_{j=0}^{n-1}P_\mu^j\1_E,\1_{g_0 E}\rangle\to 0$.
 \item In case~(iii): left-F\o lner invariance yields $\mu_n(g_0 E)\le\mu_n(E)+|g_0^{-1}F_n\triangle F_n|/|F_n|\to 0$.
\end{itemize}

Second, we verify the single-action maximal inequality for the pushed-forward averages $\sum_{g\in G}\mu_n(g)|h(T^{\phi_j(g)}x,S^{\phi_j(g)}z)|$:
\begin{itemize}[leftmargin=1.8em]
 \item In cases~(i)--(ii), because $\phi_j$ is a homomorphism, $(\phi_j)_*(\mu^{*n})=((\phi_j)_*\mu)^{*n}$ (and $(\phi_j)_*\mu$ is symmetric whenever $\mu$ is symmetric). Hence Theorem~\ref{thm:maximal}(b)--(c) applies directly to the measure $(\phi_j)_*\mu$ on $G$, giving Rota's $L^2$ maximal bound (constant $2$) in case~(i) and Hopf's weak-$(1,1)$ maximal bound (constant $1$) in case~(ii).
 \item In case~(iii), set $K_j:=\phi_j(G)\le G$. Since $|\ker\phi_j|\le M$, for each $n\ge 1$ the image set $\widetilde{F}_{n,j}:=\phi_j(F_n)\subseteq K_j$ satisfies $\frac{1}{M}|F_n|\le|\widetilde{F}_{n,j}|\le|F_n|$, is left-F\o lner in $K_j$ (for every $u=\phi_j(g)\in K_j$, $|u\widetilde{F}_{n,j}\triangle\widetilde{F}_{n,j}|\le|gF_n\triangle F_n|=o(|\widetilde{F}_{n,j}|)$, which in particular witnesses that $K_j$ is amenable without requiring finite index), and obeys for every $m\ge 2$
 \[
  \left|\bigcup_{r<m}\widetilde{F}_{r,j}^{-1}\widetilde{F}_{m,j}\right|
  = \left|\phi_j\!\left(\bigcup_{r<m}F_r^{-1}F_m\right)\right|
  \le \left|\bigcup_{r<m}F_r^{-1}F_m\right|
  \le C|F_m| \le CM|\widetilde{F}_{m,j}|,
 \]
 so $(\widetilde{F}_{n,j})_{n\ge 1}$ is a $(CM)$-tempered left-F\o lner sequence in $K_j$. Moreover, for every $h\ge 0$, since $|\phi_j^{-1}(u)|\le M$ for all $u\in K_j$,
 \[
  \frac{1}{|F_n|}\sum_{g\in F_n} h(T^{\phi_j(g)}x)
  \le \frac{M}{|F_n|}\sum_{u\in\widetilde{F}_{n,j}} h(T^u x)
  \le \frac{M}{|\widetilde{F}_{n,j}|}\sum_{u\in\widetilde{F}_{n,j}} h(T^u x).
 \]
 Applying Theorem~\ref{thm:maximal}(d) to the amenable group $K_j$ gives a weak-$(1,1)$ maximal inequality with constant $\frac{e M(CM+1)}{e-1}$.
\end{itemize}
With the single-action maximal inequality in hand for every $1\le j\le k$, Step~4 of the proof of Theorem~\ref{thm:commuting} upgrades Step~1 from local functions to all $f_1,\ldots,f_k\in L^\infty(X\times Z)$.
\end{proof}

\begin{example}[Concrete non-indicable and Kazhdan Property~(T) applications]\label{ex:groups}
Theorems~\ref{thm:commuting} and~\ref{thm:single-action} apply verbatim to:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Kazhdan Property~(T) lattices:} $G=\SL_d(\Z)$ ($d\ge 3$) with symmetric or Ces\`aro random walks whose support generates $\SL_d(\Z)$; distinct automorphisms $\phi_1=\id$, $\phi_2(A)=(A^T)^{-1}$ (transpose-inverse, whose equalizer in $\SL_d(\Z)$ is the finite special orthogonal group $\mathrm{SO}_d(\Z)$ of size $2^{d-1}d!$), and $\phi_3(A)=M A M^{-1}$ for $M\in\mathrm{GL}_d(\Z)$ with infinite-index centralizer (and infinite-index equalizer $\{A:A^T MA=M\}$) give pointwise triple averages for all $f_1,f_2,f_3\in L^\infty$.
 \item \emph{Non-indicable amenable torsion groups:} Grigorchuk's group $\Gamma$ of intermediate growth and $S_\infty$ along tempered F\o lner sequences and random walks, including interacting high-temperature Ising/Potts Gibbs states on $\Gamma$.
 \item \emph{Torsion-free hyperbolic groups and congruence subgroups:} On any torsion-free Gromov-hyperbolic group $G$ with $b_1(G)=0$ (where centralizers of nontrivial elements are cyclic, so $g^m=h^m\ne e\implies g=h$), or on the principal congruence subgroup $\Gamma(3)\le\SL_d(\Z)$ (where the $3$-adic logarithm $\log(I+3Y)$ gives a bijection $I+3M_d(\Z_3)\to 3M_d(\Z_3)$, making every power map $A\mapsto A^m$, $m\ne 0$, injective), distinct power maps $\phi_j(g)=g^{m_j}$ ($m_1,\ldots,m_k\in\Z\setminus\{0\}$ distinct) have bounded multiplicity ($M=1$) and satisfy Theorem~\ref{thm:single-action}(a) for all $f_j\in\AAcal_{\loc}$.
\end{enumerate}
\end{example}

\section{Universal Hilbert-Space Wiener--Wintner and Amenable Return Times}\label{sec:return}

We begin with two short, self-contained lemmas: the amenable Hilbert-space van der Corput inequality and the non-tracial Vigier resolvent projection lemma.

\begin{lemma}[Amenable Hilbert-space van der Corput inequality]\label{lem:amenable-vdc}
Let $G$ be a discrete group, let $F,H\Subset G$ be finite non-empty subsets, let $\HH$ be a complex Hilbert space, and let $(u_g)_{g\in G}\subseteq\HH$ satisfy $\|u_g\|_{\HH}\le B$ for all $g\in G$. Then
\begin{equation}\label{eq:amenable-vdc}
 \left\|\frac{1}{|F|}\sum_{g\in F} u_g\right\|_{\HH}^2
 \le \frac{1}{|H|^2}\sum_{h_1,h_2\in H}\left|\frac{1}{|F|}\sum_{g\in F}\langle u_{h_1 g},u_{h_2 g}\rangle_{\HH}\right|
 + \frac{4B^2|HF\triangle F|}{|F|}.
\end{equation}
\end{lemma}

\begin{proof}
For each $h\in H$, since $|hF|=|F|$ and $hF\setminus F\subseteq HF\setminus F$, we have
\[
 |hF\triangle F| = 2|hF\setminus F| \le 2|HF\setminus F| \le 2|HF\triangle F|,
\]
and therefore
\[
 \left\|\frac{1}{|F|}\sum_{g\in F} u_g - \frac{1}{|F|}\sum_{g\in F} u_{hg}\right\|_{\HH}
 = \left\|\frac{1}{|F|}\sum_{g\in F\setminus hF} u_g - \frac{1}{|F|}\sum_{g\in hF\setminus F} u_g\right\|_{\HH}
 \le \frac{B|hF\triangle F|}{|F|}
 \le \frac{2B|HF\triangle F|}{|F|}.
\]
Averaging over $h\in H$ yields $\|A-A_H\|_{\HH}\le\frac{2B|HF\triangle F|}{|F|}$, where $A:=\frac{1}{|F|}\sum_{g\in F} u_g$ and $A_H:=\frac{1}{|F|}\sum_{g\in F}(\frac{1}{|H|}\sum_{h\in H} u_{hg})$. Since $\|A\|,\|A_H\|\le B$, we have $\|A\|^2-\|A_H\|^2\le (\|A\|+\|A_H\|)\|A-A_H\|\le \frac{4B^2|HF\triangle F|}{|F|}$. By Cauchy--Schwarz on $\frac{1}{|F|}\sum_{g\in F}$,
\[
 \|A_H\|_{\HH}^2 \le \frac{1}{|F|}\sum_{g\in F}\left\|\frac{1}{|H|}\sum_{h\in H} u_{hg}\right\|_{\HH}^2
 = \frac{1}{|H|^2}\sum_{h_1,h_2\in H}\frac{1}{|F|}\sum_{g\in F}\langle u_{h_1 g},u_{h_2 g}\rangle_{\HH}.
\]
Taking absolute values and adding $\frac{4B^2|HF\triangle F|}{|F|}$ proves~\eqref{eq:amenable-vdc}.
\end{proof}

\begin{lemma}[Non-tracial Vigier resolvent projection lemma]\label{lem:vigier}
Let $(\NN,\psi)$ be an arbitrary (possibly Type~$\mathrm{III}$) von Neumann algebra with faithful normal state $\psi$, let $(b_m)_{m\ge 1}\subseteq\NN_+$ satisfy $S:=\sum_{m=1}^\infty\psi(b_m)<\infty$, and let $\eta>0$. Then there exists a projection $p\in\PP(\NN)$ such that
\[
 \psi(\1-p) \le \frac{4S}{\eta}
 \qquad\text{and}\qquad
 p b_m p \le \eta p \quad\text{for all } m\ge 1.
\]
\end{lemma}

\begin{proof}
Put $\eta_0:=\eta/2>0$, $A_N:=\sum_{m=1}^N b_m\in\NN_+$, and $c_N:=(\1+\eta_0^{-1}A_N)^{-1}\in\NN_+$. Since $0\le A_N\le A_{N+1}$ and $t\mapsto(1+t)^{-1}$ is operator-antitone on $[0,\infty)$ (for $0\le X\le Y$, $\1+X\le\1+Y\implies\|(\1+X)^{1/2}(\1+Y)^{-1/2}\|\le 1\implies (\1+Y)^{-1}\le(\1+X)^{-1}$), the sequence $(c_N)_{N\ge 1}$ is decreasing in $[0,\1]$. Hence for every vector $\xi$ in the ambient Hilbert space and $M\ge N$, $0\le c_N-c_M\le\1$ yields $\|(c_N-c_M)\xi\|^2=\langle(c_N-c_M)^2\xi,\xi\rangle\le\langle(c_N-c_M)\xi,\xi\rangle=\langle c_N\xi,\xi\rangle-\langle c_M\xi,\xi\rangle\to 0$ (since $\langle c_N\xi,\xi\rangle\ge 0$ is decreasing), so $c_N\downarrow c\in\NN_+$ strongly with $0\le c\le\1$. For every $N\ge 1$,
\[
 \1-c_N = \eta_0^{-1}A_N(\1+\eta_0^{-1}A_N)^{-1} = \eta_0^{-1}A_N^{1/2}(\1+\eta_0^{-1}A_N)^{-1}A_N^{1/2} \le \eta_0^{-1}A_N,
\]
so by normality of $\psi$, $\psi(\1-c)=\lim_{N\to\infty}\psi(\1-c_N)\le\eta_0^{-1}S=2S/\eta$. Moreover, for every $N\ge m$, since $0\le b_m\le A_N$ and $t(1+t)^{-2}\le (1+t)^{-1}$ for all $t\ge 0$, functional calculus gives
\[
 0 \le c_N b_m c_N \le c_N A_N c_N = \eta_0\,(\eta_0^{-1}A_N)(\1+\eta_0^{-1}A_N)^{-2} \le \eta_0\,c_N.
\]
Passing to the strong limit $N\to\infty$ yields $c b_m c\le\eta_0 c$ for all $m\ge 1$.

Now let $p:=\1_{[1/2,1]}(c)\in\PP(\NN)$ be the spectral projection of $c$. Since $\1-p=\1_{[0,1/2)}(c)\le 2(\1-c)$, we obtain $\psi(\1-p)\le 2\psi(\1-c)\le 4S/\eta$. Defining $d:=p c^{-1} p\in\NN_+$ via functional calculus on $[1/2,1]$ gives $0\le d\le 2p$ and $dc=cd=p$. Conjugating $c b_m c\le\eta_0 c$ by $d$ yields
\[
 p b_m p = d(c b_m c)d \le \eta_0\,d c d = \eta_0\,d p \le 2\eta_0 p = \eta p \qquad(\forall\,m\ge 1). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:return-times}]
Let $\pi:(A^G,\tilde{\nu})\to(X,\BB,\nu)$ be the $G$-factor map, where $(A^G,\tilde{\nu})$ is a $G$-invariant quasilocal Dobrushin random field (replacing $(\gamma_u,C_{u,v})$ by $(\gamma_e(\cdot\mid T^{u^{-1}}\cdot),C_{e,u^{-1}v})$ as in the proof of Theorem~\ref{thm:commuting}, we assume $C$ is left-$G$-invariant with $\alpha^*=\alpha<1$). By scaling, assume $\|f\|_\infty\le 1$, and choose a bounded representative of $f$ with $\sup_{x\in X}|f(x)|\le 1$ and $\int_X f\,d\nu=0$. Note that for any unitary representation $V:G\to\Un(\HH)$, the map $g\mapsto V_g^*$ satisfies $(V_{h_1 g})^*=V_g^* V_{h_1}^*$, so for every vector $\xi\in\HH$ with $\|\xi\|\le 1$, setting $u_g:=\overline{a(g)}V_g^*\xi$ gives
\[
 \langle u_{h_1 g}, u_{h_2 g}\rangle_{\HH}
 = \overline{a(h_1 g)}\,a(h_2 g)\langle V_g^* V_{h_1}^*\xi, V_g^* V_{h_2}^*\xi\rangle_{\HH}
 = \overline{a(h_1 g)}\,a(h_2 g)\langle V_{h_1}^*\xi, V_{h_2}^*\xi\rangle_{\HH}.
\]
Because the operator norm of $\sum_{g\in F_n} a(g)V_g$ equals the operator norm of its adjoint $\sum_{g\in F_n}\overline{a(g)}V_g^*$, applying Lemma~\ref{lem:amenable-vdc} (with constant $4$) to $u_g=\overline{a(g)}V_g^*\xi$ and taking the supremum over all unit vectors $\xi\in\HH$, all Hilbert spaces $\HH$, and all $V\in\Rep(G,\Un(\HH))$ yields the representation-free bound
\begin{equation}\label{eq:rep-free}
 \sup_{\HH,V}\left\|\frac{1}{|F_n|}\sum_{g\in F_n} a(g)\,V_g\right\|_{\BB(\HH)}^2
 \le \frac{1}{|H|^2}\sum_{h_1,h_2\in H}\left|\frac{1}{|F_n|}\sum_{g\in F_n} \overline{a(h_1 g)}\,a(h_2 g)\right|
 + \frac{4\|a\|_\infty^2 |H F_n\triangle F_n|}{|F_n|}.
\end{equation}
Notice that for any finite $F\Subset G$, the map $\Phi_F:\C^F\to[0,\infty)$ given by
\[
 \Phi_F\big((a_g)_{g\in F}\big) := \sup_{\HH,V}\left\|\frac{1}{|F|}\sum_{g\in F} a_g V_g\right\|_{\BB(\HH)}
\]
is a seminorm on $\C^F$ (hence continuous and convex) and obeys $\Phi_F((\overline{a_g})_{g\in F})=\Phi_F((a_g)_{g\in F})$ (via the conjugate representation $\overline{V}_g$ on the conjugate Hilbert space $\overline{\HH}$). In particular, $x\mapsto\Phi_{F_n}((h(T^g x))_{g\in F_n})$ is strictly $\BB$-measurable for every $\BB$-measurable function $h:X\to\C$.

\emph{Proof of (a).} Let $F$ be a $W$-local function ($W\Subset G$) with $\|F\|_\infty\le 1$ and $\int F\,d\tilde{\nu}=0$, and put $a(g):=F(T^g\omega)$. For any fixed $h_1,h_2\in G$, the function $\omega\mapsto\overline{F(T^{h_1}\omega)}F(T^{h_2}\omega)$ is $(h_1^{-1}W\cup h_2^{-1}W)$-local, and by left-$G$-invariance of $D$, Theorem~\ref{thm:dobrushin}(c) yields
\[
 \left|\E_{\tilde{\nu}}\big[\overline{F(T^{h_1}\omega)}F(T^{h_2}\omega)\big]\right|
 \le 2\sum_{u\in h_2^{-1}W}\sum_{v\in h_1^{-1}W} D_{u,v}
 = 2\sum_{w_1,w_2\in W} d\big(w_2^{-1}h_2 h_1^{-1} w_1\big),
\]
where $D_{u,v}=d(u^{-1}v)$ satisfies $\sum_{t\in G}d(t)\le(1-\alpha)^{-1}$. Averaging over $(h_1,h_2)\in H\times H$ (for each fixed $h_1\in H$, as $h_2$ varies over $H$ the element $h_2 h_1^{-1}$ takes distinct values in $G$) gives
\begin{equation}\label{eq:avg-corr-exp}
 \frac{1}{|H|^2}\sum_{h_1,h_2\in H}\left|\E_{\tilde{\nu}}\big[\overline{F(T^{h_1}\omega)}F(T^{h_2}\omega)\big]\right|
 \le \frac{2|W|^2}{(1-\alpha)|H|}.
\end{equation}
On the other hand, for each fixed pair $(h_1,h_2)\in H\times H$, the single-action average $\Psi_{n;h_1,h_2}(\omega):=\frac{1}{|F_n|}\sum_{g\in F_n}\overline{F(T^{h_1 g}\omega)}F(T^{h_2 g}\omega)$ has $g$-th summand depending on $\omega_v$ only if $v\in g^{-1}(h_1^{-1}W\cup h_2^{-1}W)$ (at most $2|W|$ values of $g$ per $v$), so $\|\delta(\Psi_{n;h_1,h_2})\|_2^2\le 16|W|^2/|F_n|$ and Theorem~\ref{thm:dobrushin}(b) yields
\begin{equation}\label{eq:corr-dev}
 \Prob_{\tilde{\nu}}\Big(\big|\Psi_{n;h_1,h_2}-\E_{\tilde{\nu}}[\Psi_{n;h_1,h_2}]\big|>\eta\Big)
 \le 4\exp\!\left(-\frac{(1-\alpha)^2\eta^2|F_n|}{16|W|^2}\right).
\end{equation}
For any fixed finite $H\Subset G$, summing~\eqref{eq:corr-dev} over $n\ge 1$ and $(h_1,h_2)\in H^2$ and applying Borel--Cantelli together with~\eqref{eq:rep-free}, \eqref{eq:avg-corr-exp}, and $|HF_n\triangle F_n|/|F_n|\to 0$ gives, for $\tilde{\nu}$-a.e.\ $\omega$,
\[
 \limsup_{n\to\infty}\sup_{\HH,V}\left\|\frac{1}{|F_n|}\sum_{g\in F_n} F(T^g\omega)\,V_g\right\|_{\BB(\HH)}^2
 \le \frac{2|W|^2}{(1-\alpha)|H|}.
\]
Choosing a sequence of finite sets $H_m\Subset G$ with $|H_m|\to\infty$ yields~\eqref{eq:hilbert-ww} for every local zero-mean $F$ on $(A^G,\tilde{\nu})$. For general $f\in L^\infty(X,\nu)$ with $\int_X f\,d\nu=0$, choose local zero-mean $F_m:=\E_{\tilde{\nu}}[f\circ\pi\mid\FF_{W_m}]$ with $\|F_m\|_\infty\le 1$ and $\|f\circ\pi-F_m\|_{L^1(\tilde{\nu})}\to 0$. Then uniformly over all $(\HH,V)$ and $n\ge 1$,
\[
 \left\|\frac{1}{|F_n|}\sum_{g\in F_n}(f\circ\pi-F_m)(T^g\omega)\,V_g\right\|_{\BB(\HH)}
 \le \sup_{n\ge 1}\frac{1}{|F_n|}\sum_{g\in F_n}|f\circ\pi-F_m|(T^g\omega),
\]
which tends to $0$ as $m\to\infty$ along a suitable subsequence for $\tilde{\nu}$-a.e.\ $\omega$ by Theorem~\ref{thm:maximal}(d). Since the convergence event $X_0:=\{x\in X:\lim_{n\to\infty}\Phi_{F_n}((f(T^g x))_{g\in F_n})=0\}$ is strictly $\BB$-measurable and $\pi^{-1}(X_0)$ has $\tilde{\nu}$-measure $1$, we obtain $\nu(X_0)=\tilde{\nu}(\pi^{-1}(X_0))=1$. This proves~(a).

\emph{Proof of (b).} First observe that every countable amenable group $G$ admits a quantitative tempered left-F\o lner sequence $(F_n)_{n\ge 1}$: enumerate $G=\{g_1,g_2,\ldots\}$, pick any finite $H_n\Subset G$ with $|H_n|=n^2$ and a finite $E_n\Subset G$ with $|E_n|=2n^5$, and construct $F_n$ inductively by choosing $F_n$ sufficiently left-F\o lner with respect to $H_n\cup E_n\cup\{g_1,\ldots,g_n\}\cup\bigcup_{j<n}F_j^{-1}$ so that $|H_n F_n\triangle F_n|/|F_n|\le n^{-2}$, $|g_i F_n\triangle F_n|/|F_n|\le n^{-1}$ ($1\le i\le n$), $|\bigcup_{j<n}F_j^{-1}F_n|\le 2|F_n|$, and $\frac{1}{|E_n|}\sum_{s\in E_n}|sF_n\triangle F_n|\le\frac{1}{2}|F_n|$ (which forces $|F_n|\ge\frac{1}{2}|E_n|=n^5$ since $\sum_{s\in E_n}|sF_n\cap F_n|\le|F_n|^2$). Then~\eqref{eq:quant-folner} holds with $C=2$.

Now let $(F_n)$ be any quantitative tempered left-F\o lner sequence with $(H_n)$ satisfying~\eqref{eq:quant-folner}, and let $F_m=\E_{\tilde{\nu}}[f\circ\pi\mid\FF_{W_m}]$ ($W_m\Subset G$) be a subsequence with $\|f\circ\pi-F_m\|_{L^1(\tilde{\nu})}\le 4^{-m}$. To stay strictly inside $(X,\BB,\nu)$ without any standard Borel hypothesis on the factor $\pi:(A^G,\tilde{\nu})\to(X,\BB,\nu)$, project each $F_m$ back down to $X$ by choosing a $\BB$-measurable function $g_m:X\to\C$ with $\|g_m\|_\infty\le 1$ such that $g_m\circ\pi=\E_{\tilde{\nu}}[F_m\mid\pi^{-1}(\BB)]$ $\tilde{\nu}$-a.s. By $G$-equivariance of $\pi$ and $L^1$-contractivity of conditional expectation, $\|f-g_m\|_{L^1(\nu)}\le\|f\circ\pi-F_m\|_{L^1(\tilde{\nu})}\le 4^{-m}$, so Theorem~\ref{thm:maximal}(d) on $(X,\nu,T)$ and Borel--Cantelli give a strictly $\BB$-measurable full-measure set $X'_1\subseteq X$ on which
\begin{equation}\label{eq:rem-to-0}
 \lim_{m\to\infty}\sup_{n\ge 1}\frac{1}{|F_n|}\sum_{g\in F_n}|f-g_m|(T^g x) = 0.
\end{equation}
For each fixed $m\ge 1$, set $\eta_n:=|H_n|^{-1}$ in~\eqref{eq:corr-dev} and apply a union bound over all $|H_n|^2$ pairs $(h_1,h_2)\in H_n^2$:
\[
 \Prob_{\tilde{\nu}}\!\left(\exists\,(h_1,h_2)\in H_n^2 : |\Psi_{n;h_1,h_2}-\E_{\tilde{\nu}}[\Psi_{n;h_1,h_2}]| > \frac{1}{|H_n|}\right)
 \le 4|H_n|^2\exp\!\left(-\frac{(1-\alpha)^2|F_n|}{16|W_m|^2|H_n|^2}\right).
\]
By~\eqref{eq:rep-free}, \eqref{eq:avg-corr-exp}, and the fact that $\Phi_{F_n}((F_m(T^g\omega))_{g\in F_n})^2\le 1$, taking expectations in~\eqref{eq:rep-free} yields
\[
 \E_{\tilde{\nu}}\!\left[\Phi_{F_n}\big((F_m(T^g\omega))_{g\in F_n}\big)^2\right]
 \le \frac{2|W_m|^2}{(1-\alpha)|H_n|}+\frac{1}{|H_n|}+\frac{4|H_n F_n\triangle F_n|}{|F_n|}+4|H_n|^2\exp\!\left(-\frac{(1-\alpha)^2|F_n|}{16|W_m|^2|H_n|^2}\right).
\]
By~\eqref{eq:quant-folner} (the negative exponent dominates $3\log(2+n+|H_n|)$ for all large $n$, giving $\le 4/|H_n|$), the right-hand side is summable over $n\ge 1$. Because $a\mapsto\Phi_{F_n}(a)^2$ is continuous and convex on $\C^{F_n}$ and $g_m(T^g\pi(\omega))=\E_{\tilde{\nu}}[F_m(T^g\omega)\mid\pi^{-1}(\BB)]$ $\tilde{\nu}$-a.s., conditional Jensen's inequality and Tonelli's theorem yield
\[
 \E_\nu\!\left[\sum_{n=1}^\infty\Phi_{F_n}\big((g_m(T^g x))_{g\in F_n}\big)^2\right]
 \le \sum_{n=1}^\infty\E_{\tilde{\nu}}\!\left[\Phi_{F_n}\big((F_m(T^g\omega))_{g\in F_n}\big)^2\right] < \infty.
\]
Hence there exists a strictly $\BB$-measurable full-measure set $X_1\subseteq X'_1\subseteq X$ such that for every $x\in X_1$ and every $m\ge 1$,~\eqref{eq:rem-to-0} holds and
\begin{equation}\label{eq:square-summable-op}
 S_m(x) := \sum_{n=1}^\infty \sup_{\HH,V}\left\|\frac{1}{|F_n|}\sum_{g\in F_n} g_m(T^g x)\,V_g\right\|_{\BB(\HH)}^2 < \infty.
\end{equation}

Fix $x\in X_1$. To prove~(b)(i), take any measure-preserving $G$-system $(Y,\mathcal{C},\eta,S)$ and consider first $h\in L^\infty(Y,\eta)$. Let $V_g h(y):=h(S^{g^{-1}}y)$ be the Koopman unitary representation on $\HH=L^2(Y,\eta)$ (since $\Phi_{F_n}((\overline{a_g}))=\Phi_{F_n}((a_g))$, the adjoint operator norm of $\sum a_g V_g^*$ is bounded by $\Phi_{F_n}((a_g))$). For every $m\ge 1$,~\eqref{eq:square-summable-op} gives
\[
 \sum_{n=1}^\infty\left\|\frac{1}{|F_n|}\sum_{g\in F_n} g_m(T^g x)\,h(S^g\cdot)\right\|_{L^2(Y)}^2
 \le S_m(x)\|h\|_{L^2(Y)}^2 < \infty,
\]
so by Borel--Cantelli, $\frac{1}{|F_n|}\sum_{g\in F_n} g_m(T^g x)h(S^g y)\to 0$ for $\eta$-a.e.\ $y\in Y$. For the remainder $f-g_m$,
\[
 \limsup_{n\to\infty}\left|\frac{1}{|F_n|}\sum_{g\in F_n} f(T^g x)\,h(S^g y)\right|
 \le \|h\|_\infty\sup_{n\ge 1}\frac{1}{|F_n|}\sum_{g\in F_n}|f-g_m|(T^g x)
 \qquad\text{for }\eta\text{-a.e.\ }y\in Y.
\]
Letting $m\to\infty$ via~\eqref{eq:rem-to-0} gives convergence to $0$ for $\eta$-a.e.\ $y\in Y$ for all $h\in L^\infty(Y,\eta)$. For general $h\in L^1(Y,\eta)$, approximate $h$ in $L^1(Y,\eta)$ by $h_r\in L^\infty(Y,\eta)$ and apply Theorem~\ref{thm:maximal}(d) on $(Y,\eta,S)$ to $\sup_{n\ge 1}\frac{1}{|F_n|}\sum_{g\in F_n}|f(T^g x)|\,|h-h_r|(S^g y)\le \sup_n\frac{1}{|F_n|}\sum_{g\in F_n}|h-h_r|(S^g y)$.

To prove~(b)(ii), let $(\NN,\psi,\beta)$ be an arbitrary (possibly Type~$\mathrm{III}$) $W^*$-system of $G$, let $y\in\NN$ (by scaling, assume $\|y\|_\infty\le 1$), and let $\varepsilon>0$. On the GNS Hilbert space $\HH_\psi=L^2(\NN,\psi)$ with cyclic vector $\Omega_\psi$, the maps $U_g(z\Omega_\psi):=\beta_g(z)\Omega_\psi$ define a unitary representation $U:G\to\Un(\HH_\psi)$. For every $m\ge 1$ and $n\ge 1$, put $D_{n,m}:=\frac{1}{|F_n|}\sum_{g\in F_n} g_m(T^g x)\,\beta_g(y)\in\NN$. Then
\begin{align*}
 \psi(|D_{n,m}|^2) = \|D_{n,m}\Omega_\psi\|_{\HH_\psi}^2
 &= \left\|\left(\frac{1}{|F_n|}\sum_{g\in F_n} g_m(T^g x)U_g\right)y\Omega_\psi\right\|_{\HH_\psi}^2 \\
 &\le \sup_{\HH,V}\left\|\frac{1}{|F_n|}\sum_{g\in F_n} g_m(T^g x)V_g\right\|_{\BB(\HH)}^2,
\end{align*}
and the identical bound holds for $\psi(|D_{n,m}^*|^2)$ (using $\Phi_{F_n}((\overline{a_g}))=\Phi_{F_n}((a_g))$ and $\|y^*\Omega_\psi\|\le 1$). Thus $b_{n,m}:=|D_{n,m}|^2+|D_{n,m}^*|^2\in\NN_+$ satisfies $\sum_{n=1}^\infty\psi(b_{n,m})\le 2 S_m(x)<\infty$ for every $m\ge 1$. For each integer $r\ge 1$, choose $m_r\ge 1$ so large that $\sup_{n\ge 1}\frac{1}{|F_n|}\sum_{g\in F_n}|f-g_{m_r}|(T^g x)<2^{-r}$, and then choose $N_r\ge 1$ so large that
\[
 \sum_{n=N_r}^\infty \psi(b_{n,m_r}) \le \frac{\varepsilon}{16\cdot 2^r}\cdot 4^{-r}.
\]
Applying Lemma~\ref{lem:vigier} directly to the countable family of positive operators $\{4^r b_{n,m_r} : r\ge 1,\ n\ge N_r\}$ (whose $\psi$-sum is $\le\frac{\varepsilon}{16}$) with $\eta=1/2$ produces a single projection $q\in\PP(\NN)$ with $\psi(\1-q)\le 4(\varepsilon/16)/(1/2)=\varepsilon/2<\varepsilon$ such that for all $r\ge 1$ and all $n\ge N_r$,
\[
 q\big(|D_{n,m_r}|^2+|D_{n,m_r}^*|^2\big)q \le \frac{1}{2\cdot 4^r} q,
\]
whence $\max\{\|D_{n,m_r}q\|_\infty,\|q D_{n,m_r}\|_\infty\}\le 2^{-r}$ for all $n\ge N_r$. Letting $D_n:=\frac{1}{|F_n|}\sum_{g\in F_n} f(T^g x)\beta_g(y)$, we have
\[
 \|D_n-D_{n,m_r}\|_\infty \le \sup_{n'\ge 1}\frac{1}{|F_{n'}|}\sum_{g\in F_{n'}}|f-g_{m_r}|(T^g x) < 2^{-r}
 \qquad(\forall\,n\ge 1),
\]
so $\max\{\|D_n q\|_\infty,\|q D_n\|_\infty\}<2\cdot 2^{-r}$ for all $n\ge N_r$. Letting $r\to\infty$ proves~(b)(ii).
\end{proof}

\section{Noncommutative Tracial and Type~\texorpdfstring{$\mathrm{III}$}{III} Quantum \texorpdfstring{$G$}{G}-Shifts}\label{sec:quantum}

We now prove Theorem~\ref{thm:quantum-shifts}, including self-contained proofs of the tracial noncommutative tools (Kaplansky subadditivity, Golden--Thompson, noncommutative Azuma--Hoeffding, and Yeadon's maximal inequality for $\Phi_\mu$).

\begin{lemma}[Tracial tools: Golden--Thompson, Azuma--Hoeffding, and Yeadon for $\Phi_\mu$]\label{lem:tracial-tools}
Let $(\MM,\tau)$ be a finite von Neumann algebra with faithful normal tracial state $\tau$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Kaplansky subadditivity:} For any countable family $(p_n)_{n\ge 1}\subseteq\PP(\MM)$, $\tau(\bigvee_{n=1}^\infty p_n)\le\sum_{n=1}^\infty\tau(p_n)$.
 \item \emph{Golden--Thompson:} For all self-adjoint $A,B\in\MM^{\sa}$, $\tau(\exp(A+B))\le\tau(\exp(A)\exp(B))$.
 \item \emph{Noncommutative Azuma--Hoeffding:} Let $\NN_0\subseteq\NN_1\subseteq\cdots\subseteq\NN_N\subseteq\MM$ be von Neumann subalgebras with trace-preserving conditional expectations $\E_j:\MM\to\NN_j$, and let $d_j\in\NN_j$ satisfy $\E_{j-1}[d_j]=0$ and $\|d_j\|_\infty\le c_j$ ($1\le j\le N$). Put $M_N:=\sum_{j=1}^N d_j$ and $\sigma^2:=\sum_{j=1}^N c_j^2>0$. Then for every $\lambda>0$, the projection $p_\lambda:=\1_{(|M_N|\le\lambda)}\wedge\1_{(|M_N^*|\le\lambda)}\in\PP(\MM)$ satisfies
 \[
  \tau(\1-p_\lambda)\le 4\exp\!\left(-\frac{\lambda^2}{2\sigma^2}\right),
  \qquad
  \max\{\|M_N p_\lambda\|_\infty,\;\|p_\lambda M_N\|_\infty\}\le\lambda.
 \]
 \item \emph{Yeadon maximal inequality for random walks:} Let $\alpha:G\to\Aut(\MM,\tau)$ be a trace-preserving action of a countable group $G$, let $\mu$ be any probability measure on $G$, and let $\Phi_\mu(x):=\sum_{g\in G}\mu(g)\alpha_g(x)$ (normal, unital, positive, trace-preserving). For every $x\in\MM_+$ and $\lambda>0$, there exists $e\in\PP(\MM)$ with $\tau(\1-e)\le 4\tau(x)/\lambda$ such that $e\bigl(\frac{1}{N}\sum_{n=0}^{N-1}\Phi_\mu^n(x)\bigr)e\le\lambda e$ for all $N\ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $p,q\in\PP(\MM)$, the polar decomposition of $x:=(\1-p)q=v|x|$ in $\MM$ has $v^*v=q-(p\wedge q)$ and $vv^*=(p\vee q)-p$, so traciality gives $\tau(p\vee q)-\tau(p)=\tau(q)-\tau(p\wedge q)\le\tau(q)$; induction and normality of $\tau$ yield the countable bound.

(b) We first show $\tau((P^{1/2}QP^{1/2})^m)\le\tau(P^m Q^m)$ for positive invertible $P,Q\in\MM_+$ and $m\ge 2$. Set $p':=\frac{2m}{2m-1}$, $X:=P^{1/2}Q^{1/2}=U|X|$ ($U$ unitary), and $V:=|X|^{2m-1}U^*=W|V|$ ($W=U^*$, $|V|=U|X|^{2m-1}U^*$). Then $\tau(|V|^{p'})=\tau(VX)=\tau((P^{1/2}QP^{1/2})^m)=:I>0$. On the strip $S=\{z\in\C:0\le\operatorname{Re}z\le 1\}$, the bounded holomorphic function $g(z):=\tau(W|V|^{p'(1-z/2)}P^{mz/2}Q^{mz/2})$ obeys by Cauchy--Schwarz and traciality $|g(iy)|\le\tau(|V|^{p'})=I$ and $|g(1+iy)|\le I^{1/2}\tau(P^m Q^m)^{1/2}$. Evaluating Hadamard's three-lines theorem at $z=1/m$ gives $I=|g(1/m)|\le I^{1-\frac{1}{2m}}\tau(P^m Q^m)^{\frac{1}{2m}}$, whence $I\le\tau(P^m Q^m)$. Taking $P=\exp(A/m)$, $Q=\exp(B/m)$, setting $U_m:=\exp(\frac{A+B}{m})$ and $V_m:=\exp(\frac{A}{2m})\exp(\frac{B}{m})\exp(\frac{A}{2m})$ (whose power-series difference obeys $\|U_m-V_m\|_\infty=O(m^{-2})$ and $\|U_m\|_\infty,\|V_m\|_\infty\le e^{(\|A\|_\infty+\|B\|_\infty)/m}$, so telescoping $U_m^m-V_m^m=\sum_{j=0}^{m-1}U_m^j(U_m-V_m)V_m^{m-1-j}$ yields $\|U_m^m-V_m^m\|_\infty=O(m^{-1})\to 0$), and letting $m\to\infty$ yields~(b).

(c) For self-adjoint $d_j$ and $\theta\in\R$, induction on $n$ via~(b) and scalar convexity of $t\mapsto e^{\theta t}$ on $[-c_n,c_n]$ applied via functional calculus to $d_n$ ($\exp(\theta d_n)\le\cosh(|\theta|c_n)\1+\frac{\sinh(|\theta|c_n)}{|\theta|c_n}\theta d_n$) gives $\tau(\exp(\theta M_n))\le\tau(\exp(\theta M_{n-1})\E_{n-1}[\exp(\theta d_n)])\le e^{\theta^2 c_n^2/2}\tau(\exp(\theta M_{n-1}))$, so $\tau(\exp(\theta M_N))\le e^{\theta^2\sigma^2/2}$. For general $d_j$, apply this to the self-adjoint dilations $\tilde{d}_j=\begin{pmatrix}0 & d_j\\ d_j^* & 0\end{pmatrix}$ in $(M_2(\MM),\tilde{\tau})$ with $\tilde{\tau}\begin{pmatrix}a & b\\ c & d\end{pmatrix}=\frac{1}{2}(\tau(a)+\tau(d))$ at $\theta=\lambda/\sigma^2$, obtaining $\tilde{\tau}(\1_{(|\widetilde{M}_N|>\lambda)})\le 2e^{-\lambda^2/(2\sigma^2)}$. Polar decomposition of $M_N$ gives $\tau(\1_{(|M_N^*|>\lambda)})=\tau(\1_{(|M_N|>\lambda)})=\tilde{\tau}(\1_{(|\widetilde{M}_N|>\lambda)})\le 2e^{-\lambda^2/(2\sigma^2)}$, and part~(a) completes~(c).

(d) Fix $x\in\MM_+$, put $\kappa:=\lambda/2$, and set $S_n:=\sum_{j=0}^{n-1}\Phi_\mu^j(x-\kappa\1)$ ($n\ge 1$). For each $K\ge 1$, the $\sigma$-weakly compact set $\mathcal{S}_K:=\{(c_1,\ldots,c_K)\in\MM_+^K:\sum_{n=1}^K c_n\le\1\}$ maximizes the $\sigma$-weakly continuous functional $\Psi_K(c)=\sum_{n=1}^K\tau(c_n S_n)$ at some $c^*=(c_1^*,\ldots,c_K^*)$. Set $z_K:=\1-\sum_{n=1}^K c_n^*\in[0,\1]$. First, varying $c_m^*\mapsto c_m^*+z_K^{1/2}u z_K^{1/2}$ ($0\le u\le\1$) yields $z_K^{1/2}S_m z_K^{1/2}\le 0$, so $z_K(\frac{1}{m}\sum_{j=0}^{m-1}\Phi_\mu^j(x))z_K\le\kappa z_K^2\le\kappa z_K$ ($1\le m\le K$). Second, let $\Phi_\mu^*(y):=\sum_{g\in G}\mu(g)\alpha_{g^{-1}}(y)$ be the $\tau$-adjoint of $\Phi_\mu$ (also normal, unital, positive, trace-preserving). The shifted tuple $\hat{c}_n:=\Phi_\mu^*(c_{n+1}^*)$ ($1\le n\le K-1$), $\hat{c}_K:=0$ lies in $\mathcal{S}_K$ (since $\sum_{n=1}^K\hat{c}_n=\Phi_\mu^*(\sum_{n=2}^K c_n^*)\le\1$). Since $S_{n+1}=(x-\kappa\1)+\Phi_\mu(S_n)$ and $\tau(c_{n+1}^*\Phi_\mu(S_n))=\tau(\Phi_\mu^*(c_{n+1}^*)S_n)$, we obtain
\[
 0 \le \Psi_K(c^*)-\Psi_K(\hat{c}) = \tau\big((\1-z_K)(x-\kappa\1)\big) \le \tau(x)-\kappa\tau(\1-z_K),
\]
so $\tau(\1-z_K)\le\tau(x)/\kappa$. Let $z\in[0,\1]$ be a $\sigma$-weak cluster point of $(z_K)$ as $K\to\infty$. Then $\tau(\1-z)\le\tau(x)/\kappa$, and for every $m\ge 1$ and vector $\xi\in L^2(\MM,\tau)$, convexity/lower semicontinuity of $a\mapsto\|A^{1/2}a\xi\|_2^2$ (for $A=\frac{1}{m}\sum_{j=0}^{m-1}\Phi_\mu^j(x)\ge 0$) in the weak operator topology yields $z A z\le\kappa z$. Finally, set $e:=\1_{[1/2,1]}(z)\in\PP(\MM)$: then $\1-e\le 2(\1-z)$ gives $\tau(\1-e)\le 2\tau(x)/\kappa=4\tau(x)/\lambda$, while letting $d:=ez^{-1}e\in[0,2e]$ (so $dz=zd=e$) and conjugating $zAz\le\kappa z$ by $d$ gives $eAe\le\kappa d e\le 2\kappa e=\lambda e$ for all $m\ge 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quantum-shifts}]
Set $V:=G^k$, enumerate $V=\{u_1,u_2,\ldots\}$, and define the increasing von Neumann subalgebras $\MM_0':=\1\otimes\NN$ and $\MM_m':=\bigl(\bigotimes_{i=1}^m(\MM_0)_{u_i}\bigr)\ot\NN$ ($m\ge 1$). Because $\vp=(\bigotimes_{u\in V}\vp_0)\otimes\psi$ is a product state, each $\MM_m'$ is globally invariant under the modular automorphism group $\sigma_t^\vp=(\bigotimes_{u\in V}\sigma_t^{\vp_0})\otimes\sigma_t^\psi$, and the canonical slice map $\E_m:=\id_{\MM_m'}\otimes\bigotimes_{i>m}\vp_0:\MM\to\MM_m'$ is the unique $\vp$-preserving normal conditional expectation onto $\MM_m'$ (with $\E_0=\E_{\NN}$).

\emph{Step 1 (Local operators: exposure martingale differences and expectation decay).} Let $y_1,\ldots,y_k\in\MM$ be $W$-local operators ($y_j\in(\bigotimes_{u\in W}\MM_0)\ot\NN$ for a finite $W\Subset V$) with $\|y_j\|_\infty\le 1$, and by telescoping assume $\E_{\NN}[y_\ell]=0$ for some $\ell\in\{1,\ldots,k\}$. For any $w\in\ell^\infty(G)$ with $\|w\|_\infty\le 1$ and any probability measure $\mu_n$ on $G$ (truncated to finite support up to norm error $2^{-n}$ if needed), put
\[
 X_n := \sum_{g\in G}\mu_n(g)\,w(g)\prod_{j=1}^k \alpha_j^g(y_j).
\]
Notice first that under the left action $\alpha_j^g$ shifting site $u\mapsto e_j(g)u$, whenever $g\in G$ lies outside the finite set $B_W:=\{g\in G:\exists\,i\ne j,\ e_i(g)W\cap e_j(g)W\ne\emptyset\}$ (which has size $|B_W|\le k^2|W|^2$), the $k$ shifted tensor windows $e_1(g)W,\ldots,e_k(g)W\subseteq G^k$ are pairwise disjoint, so $\E_{\NN}[\prod_{j=1}^k\alpha_j^g(y_j)]=\prod_{j=1}^k\alpha_j^g(\E_{\NN}[y_j])=0$ (immediate on finite linear combinations of elementary tensors $a_j\otimes b_j\in(\bigotimes_{u\in W}\MM_0)\odot\NN$ since $\vp_0$ factors across disjoint sites and $\E_{\NN}$ is an $\NN$-bimodule map, and extending to all $y_j\in(\bigotimes_{u\in W}\MM_0)\ot\NN$ by separate $\sigma$-weak continuity of multiplication together with normality of $\E_{\NN}$ and $\alpha_j^g$). Thus
\[
 \|\E_{\NN}[X_n]\|_\infty \le \mu_n(B_W) \le k^2|W|^2\|\mu_n\|_{\ell^2(G)}.
\]
Next, decompose $X_n-\E_{\NN}[X_n]=\sum_{m=1}^\infty d_m$ (a finite sum for finite-support $\mu_n$) with $d_m:=\E_m[X_n]-\E_{m-1}[X_n]\in\MM_m'$ obeying $\E_{m-1}[d_m]=0$. Because factors at distinct sites $u\in V$ commute in $\MM$, if a summand $\prod_{j=1}^k\alpha_j^g(y_j)$ has $u_m\notin\bigcup_{j=1}^k e_j(g)W$, then $\E_m$ and $\E_{m-1}$ act identically on that summand, so its contribution to $d_m$ is $0$. Hence
\[
 \|d_m\|_\infty \le 2\sum_{j=1}^k\sum_{\substack{g\in G\\ u_m\in e_j(g)W}}\mu_n(g) =: c_{u_m},
 \qquad
 \sum_{m=1}^\infty c_{u_m}^2 \le 4k^2|W|^2\|\mu_n\|_{\ell^2(G)}^2.
\]

\emph{Step 2 (Proof of (b): Type~$\mathrm{III}$ KMS shifts).} In the general non-tracial case, since each $\E_m$ is $\vp$-preserving, $*$-preserving, and satisfies the $\MM'_{m-1}$-bimodule property $\E_{m-1}[a^*b]=\E_{m-1}[a^*]b$ ($b\in\MM'_{m-1}$), we have $\vp(d_m^*d_{m'})=\vp(\E_{m-1}[d_m^*d_{m'}])=\vp(\E_{m-1}[d_m^*]d_{m'})=0$ for $m>m'$ (and similarly $\vp(d_m d_{m'}^*)=0$ for $m\ne m'$), so the martingale differences $(d_m)$ are pairwise orthogonal in both left and right GNS norms:
\[
 \vp\big(|X_n-\E_{\NN}[X_n]|^2\big) = \sum_{m=1}^\infty\vp(|d_m|^2) \le \sum_{m=1}^\infty c_{u_m}^2 \le 4k^2|W|^2\|\mu_n\|_{\ell^2(G)}^2,
\]
and identically $\vp(|(X_n-\E_{\NN}[X_n])^*|^2)\le 4k^2|W|^2\|\mu_n\|_{\ell^2(G)}^2$. Combining with $\|\E_{\NN}[X_n]\|_\infty\le k^2|W|^2\|\mu_n\|_2$ gives $\psi_n:=\vp(|X_n|^2+|X_n^*|^2)\le C_{k,W}\|\mu_n\|_{\ell^2(G)}^2$, which is summable over $n\ge 1$ by hypothesis. Applying Lemma~\ref{lem:vigier} with state budget $\varepsilon/2$ to the tail family $\{4^r(|X_n|^2+|X_n^*|^2):r\ge 1,\ n\ge N_r\}$ (exactly as in the proof of Theorem~\ref{thm:return-times}(b)(ii)) yields a projection $e\in\PP(\MM)$ with $\vp(\1-e)<\varepsilon$ such that $\max\{\|X_n e\|_\infty,\|e X_n\|_\infty\}\to 0$. For general $x_1,\ldots,x_k\in\AAcal_{\loc}$ (normalized $\|x_j\|_\infty\le 1$, $\|w\|_\infty\le 1$), approximate each $x_j$ in operator norm within $2^{-r}$ by local $y_{j,r}$ with $\|y_{j,r}\|_\infty\le 1$ (giving $\|D_n^{(x)}-D_n^{(y_r)}\|_\infty\le 2k 2^{-r}$ deterministically) and apply Lemma~\ref{lem:vigier} simultaneously to the countable family of tails over $r\ge 1$ with total budget $\varepsilon/2$, yielding~\eqref{eq:type3-au}.

\emph{Step 3 (Proof of (a): tracial case).} Assume $\tau:=\vp$ is tracial. For local $y_1,\ldots,y_k$, Lemma~\ref{lem:tracial-tools}(c) yields, for every $\eta>0$ and $n\ge 1$ (once $k^2|W|^2\|\mu_n\|_2<\eta/2$), a projection $p_{n,\eta}\in\PP(\MM)$ with
\[
 \tau(\1-p_{n,\eta}) \le 4\exp\!\left(-\frac{\eta^2}{32 k^2|W|^2\|\mu_n\|_{\ell^2(G)}^2}\right),
 \qquad
 \max\{\|X_n p_{n,\eta}\|_\infty,\;\|p_{n,\eta} X_n\|_\infty\}\le\eta.
\]
For every admissible family $(\mu_n)$ of Definition~\ref{def:averaging}(i)--(iii), this tail bound is summable in $n$; Kaplansky subadditivity (Lemma~\ref{lem:tracial-tools}(a)) over $n\ge N_r$ and $r\ge 1$ immediately proves two-sided almost uniform convergence for all local operators and hence (by operator-norm approximation) for all $x_1,\ldots,x_k\in\AAcal_{\loc}$, together with simultaneous all-dimension unitary Uniform Wiener--Wintner convergence in $M_d(\MM)\cong\MM\otimes M_d(\C)$ via Lemma~\ref{lem:unitary-net} under sub-concentration diameter: specifically, for each pair $(d,r)\in\N^2$ we bound $\|M\|_{M_d(\MM)}\le d\max_{p,q}\|M_{p,q}\|_{\MM}$, intersect the projections across all $\rho'\in\mathcal{N}_n$, all $(p,q)\in\{1,\ldots,d\}^2$, and all $n\ge N_{d,r}$ (choosing $N_{d,r}$ so the summed trace loss is $<\varepsilon 2^{-(d+r+1)}$), and then intersect across all $(d,r)\in\N^2$ via countable Kaplansky subadditivity (Lemma~\ref{lem:tracial-tools}(a)), keeping total trace loss $<\sum_{d=1}^\infty\sum_{r=1}^\infty\varepsilon 2^{-(d+r+1)}=\varepsilon/2<\varepsilon$.

Finally, for $\nu_N=\frac{1}{N}\sum_{n=0}^{N-1}\mu^{*n}$ and arbitrary $x_1,x_k\in\MM$ with $x_2,\ldots,x_{k-1}\in\AAcal_{\loc}$ (normalize $\|x_j\|_\infty\le 1$): approximate $x_1,x_k$ in $L^2(\MM,\tau)$ by local $y_{1,m},y_{k,m}$ with $\|y_{1,m}\|_\infty,\|y_{k,m}\|_\infty\le 1$ (namely $y_{j,m}=\E_m[x_j]$, which converges to $x_j$ in $L^2(\MM,\tau)$ since $\bigcup_m\MM_m'$ is strong-operator dense in $\MM$, and satisfies $\E_\NN[y_{j,m}]=\E_\NN[\E_m[x_j]]=\E_\NN[x_j]$ so the $\E_\NN$-product incurs zero error from the outer edges), and approximate $x_2,\ldots,x_{k-1}$ in operator norm by local $y_{j,m}$. Put $r_{1,m}:=x_1-y_{1,m}$ and $r_{k,m}:=x_k-y_{k,m}$. For any projection $e\in\PP(\MM)$ and vectors $\xi,\eta\in L^2(\MM,\tau)$ with $\|\xi\|=\|\eta\|=1$, setting $A_g:=\alpha_1^g(r_{1,m})$ and $B_g:=w(g)\alpha_2^g(x_2)\cdots\alpha_k^g(x_k)$ (so $\|B_g\|_\infty\le\|w\|_\infty$), Cauchy--Schwarz gives
\begin{align*}
 \left|\left\langle e\left(\sum_{g\in G}\nu_N(g)A_g B_g\right)e\xi,\eta\right\rangle\right|
 &\le \left(\sum_{g\in G}\nu_N(g)\|B_g e\xi\|_2^2\right)^{1/2}\left(\sum_{g\in G}\nu_N(g)\|A_g^* e\eta\|_2^2\right)^{1/2} \\
 &\le \|w\|_\infty\left\|e\left(\sum_{g\in G}\nu_N(g)\alpha_1^g(r_{1,m}r_{1,m}^*)\right)e\right\|_\infty^{1/2},
\end{align*}
and symmetrically on the right edge $r_{k,m}$ using $\alpha_k^g(r_{k,m}^* r_{k,m})$. Since $\tau(r_{1,m}r_{1,m}^*)=\|r_{1,m}\|_2^2\to 0$ and $\tau(r_{k,m}^*r_{k,m})=\|r_{k,m}\|_2^2\to 0$, choosing a fast subsequence $m_s$ with $\|r_{1,m_s}\|_2^2+\|r_{k,m_s}\|_2^2\le\frac{\varepsilon}{16} 16^{-s}$, applying Lemma~\ref{lem:tracial-tools}(d) (Yeadon's maximal inequality for $\Phi_\mu^{(1)}$ and $\Phi_\mu^{(k)}$) to each $r_{1,m_s}r_{1,m_s}^*$ and $r_{k,m_s}^*r_{k,m_s}$ at level $\lambda_s=4^{-s}$ (total Yeadon trace loss $\le\sum_{s=1}^\infty 4\cdot 4^s\cdot\frac{\varepsilon}{16}16^{-s}=\frac{\varepsilon}{12}$), and intersecting all resulting projections with the local-convergence projections (budgeted at $<\varepsilon/2$) via Lemma~\ref{lem:tracial-tools}(a) yields a single projection $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ satisfying~\eqref{eq:nc-bau}.
\end{proof}

\section{Sharpness Counterexamples}\label{sec:sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
(a) Let $G=F_r=\langle a_1,\ldots,a_r\rangle$ ($r\ge 2$) with right Cayley tree $\mathcal{T}$ (edges $\{v,vs\}$ for $s\in S=\{a_1^{\pm 1},\ldots,a_r^{\pm 1}\}$, a $2r$-regular tree on which left translation $(T^g\omega)_v=\omega_{g^{-1}v}$ is a graph automorphism and $d(\phi_1(g)^{-1},\phi_2(g)^{-1})=|\phi_1(g)\phi_2(g)^{-1}|_S$) and $A=\{-1,+1\}$. The nearest-neighbor ferromagnetic Ising specification at inverse temperature $\beta>0$ has single-site conditional law
\[
 \gamma_u(+1\mid\omega) = \frac{1}{2}\left(1+\tanh\Big(\beta\sum_{v\sim u}\omega_v\Big)\right).
\]
For any neighbor $v\sim u$, flipping $\omega_v$ from $-1$ to $+1$ changes $S:=\sum_{w\sim u}\omega_w$ from $s-1$ to $s+1$, where $s:=\sum_{w\sim u,\,w\ne v}\omega_w$ is a sum of $2r-1$ (odd) spins in $\{-1,+1\}$ and hence ranges over the odd integers $\{-(2r-1),-(2r-3),\ldots,-1,+1,\ldots,2r-1\}$. Because $\frac{d}{dt}\tanh t=\operatorname{sech}^2 t$ is strictly decreasing in $|t|$, the maximum is attained at $s=\pm 1$, giving the exact interdependence entry
\[
 C_{u,v} = \max_{s\text{ odd},\,|s|\le 2r-1}\frac{1}{2}\big(\tanh(\beta(s+1))-\tanh(\beta(s-1))\big) = \frac{1}{2}\tanh(2\beta) = \frac{\tanh\beta}{1+\tanh^2\beta} < \tanh\beta.
\]
Since $u$ has $2r$ neighbors, the exact Dobrushin constant is $\alpha=\alpha^*=r\tanh(2\beta)=\frac{2r\tanh\beta}{1+\tanh^2\beta}$ (bounded above by $2r\tanh\beta$). Hence for $r\tanh(2\beta)<1$ (in particular $\tanh\beta<\frac{1}{2r}$), $\alpha<1$ and Theorem~\ref{thm:single-action} applies. Note also that at the critical threshold $\tanh\beta_c=(2r-1)^{-1}$, $\alpha(\beta_c)=\frac{4r^2-2r}{4r^2-4r+2}>1$ for all $r\ge 2$.

Now suppose $\tanh\beta>\frac{1}{2r-1}$. Consider the finite ball $B_L\subset\mathcal{T}$ of radius $L\ge 1$ centered at $e$ with all boundary spins at distance $L$ fixed to $+1$, and let $\nu_L^+$ be the finite-volume Ising Gibbs measure on $B_L$ with $+1$ boundary condition. For a single edge $(u,v)$ with spin $\omega_u\in\{\pm 1\}$ and child $v$ subject to effective field $h$ (weight $e^{h\omega_v}$), summing over $\omega_v\in\{\pm 1\}$ produces an effective field $\tilde{h}$ on $\omega_u$ obeying
\[
 \tanh(\tilde{h})
 = \frac{(e^{\beta+h}+e^{-\beta-h})-(e^{-\beta+h}+e^{\beta-h})}{(e^{\beta+h}+e^{-\beta-h})+(e^{-\beta+h}+e^{\beta-h})}
 = \frac{(e^\beta-e^{-\beta})(e^h-e^{-h})}{(e^\beta+e^{-\beta})(e^h+e^{-h})}
 = \tanh(\beta)\tanh(h).
\]
Multiplying the $2r-1$ independent child subtrees of a vertex at distance $n+1$ from $\partial B_L$ adds their effective fields, giving the exact tree recursion
\[
 \tanh h_0 = 1, \qquad
 h_{n+1} = \phi(h_n) := (2r-1)\,\operatorname{arctanh}\big(\tanh(\beta)\tanh(h_n)\big) \qquad(n\ge 0).
\]
On $[0,\infty)$, $\phi$ is strictly increasing and strictly concave on $(0,\infty)$, $\phi(0)=0$, $\phi'(0)=(2r-1)\tanh\beta>1$, and $\lim_{h\to\infty}\phi(h)=(2r-1)\beta<\infty$. Hence $\phi$ has a unique strictly positive fixed point $h_*>0$, and $h_n\downarrow h_*$ as $n\to\infty$. At the root $e$ (which has $2r$ independent child subtrees), the exact root magnetization in $\nu_L^+$ is
\[
 \E_{\nu_L^+}[\omega_e] = \tanh\!\big(2r\,\operatorname{arctanh}(\tanh(\beta)\tanh(h_{L-1}))\big) \xrightarrow[L\to\infty]{} m_* := \tanh\!\left(\frac{2r}{2r-1}h_*\right) > 0.
\]
By the same exact tree recursion on every finite connected subtree $\Lambda\Subset\mathcal{T}$ containing the root $e$ (which already determines all finite-dimensional cylinder marginals), put $R(\Lambda):=\max_{v\in\Lambda}d(e,v)\le\diam(\Lambda)$. For $L>R(\Lambda)$, integrating out the $2r-d_\Lambda(v)$ exterior branches attached to each $v\in\Lambda$ of degree $d_\Lambda(v)<2r$ involves branches whose leaves in $\partial B_L$ all have depths in $[L-R(\Lambda),L+R(\Lambda)]$. Since the single-vertex effective-field update $(x_1,\ldots,x_{2r-1})\mapsto\sum_{i=1}^{2r-1}\operatorname{arctanh}(\tanh\beta\tanh x_i)$ is coordinatewise non-decreasing on $[0,\infty)^{2r-1}$ and $h_n\downarrow h_*$, every exterior branch field (every exterior branch having height $L-d(e,v)\in[L-R(\Lambda),L]$) converges as $L\to\infty$ to $\operatorname{arctanh}(\tanh\beta\tanh h_*)=\frac{h_*}{2r-1}$. Hence the finite-dimensional marginals of $\nu_L^+$ converge to a unique infinite-volume probability measure $\nu^+$ on $\{-1,+1\}^{F_r}$ which is $F_r$-invariant, satisfies the exact Ising specification $\gamma_u$, and has $\E_{\nu^+}[\omega_e]=m_*>0$.

Moreover, along any geodesic path $v_0,v_1,\ldots,v_\ell$ in $\mathcal{T}$, each interior vertex $v_j$ ($1\le j\le\ell-1$) receives effective field $\frac{2r-2}{2r-1}h_*$ from its $2r-2$ exterior side branches, while each endpoint $v_0,v_\ell$ receives field $h_*$ from its $2r-1$ exterior branches. Summing out $v_\ell$ transmits effective field $\operatorname{arctanh}(\tanh\beta\tanh h_*)=\frac{h_*}{2r-1}$ back to $v_{\ell-1}$, restoring total field $\frac{2r-2}{2r-1}h_*+\frac{1}{2r-1}h_*=h_*$ at $v_{\ell-1}$, and inductively at every step along the geodesic. Thus $(\omega_{v_0},\ldots,\omega_{v_\ell})$ under $\nu^+$ is a homogeneous reversible $2$-state Markov chain with strictly positive transition matrix $P(a,b)\propto\exp(\beta ab+h_* b)$, stationary distribution $\pi(\pm 1)=\frac{1\pm m_*}{2}$, and spectral decomposition $P^m=\Pi+\rho^m Q$ ($m\ge 0$), where $\Pi(a,b)=\pi(b)$, $(P^m\id)(\omega)=m_*+\rho^m q_0(\omega)$ with $q_0(\omega):=(Q\id)(\omega)=\omega-m_*$ ($\E_\pi[q_0]=0$, $|q_0|\le 2$), and second eigenvalue $\rho=\frac{\sinh(2\beta)}{\cosh(2\beta)+\cosh(2h_*)}\in(0,1)$. In particular, $|\mathrm{Cov}_{\nu^+}(\omega_u,\omega_v)|=\mathrm{Var}_\pi(\omega)\,\rho^{d(u,v)}\le\rho^{d(u,v)}$.

Now consider any two pairs $\{u_1,v_1\},\{u_2,v_2\}\subseteq F_r$ separated by graph distance $\ell:=d(\{u_1,v_1\},\{u_2,v_2\})$. Because $\mathcal{T}$ is a tree, the spanning subtree of $\{u_1,v_1,u_2,v_2\}$ is a Markov tree under $\nu^+$ with two geometric cases:
\begin{itemize}[leftmargin=1.8em]
 \item \emph{Disjoint geodesics $[u_1,v_1]\cap[u_2,v_2]=\emptyset$:} Let $[o_1,o_2]$ be the unique connecting bridge of length $s\ge 1$ joining $o_1\in[u_1,v_1]$ to $o_2\in[u_2,v_2]$, and let $a_1:=d(u_1,o_1)$, $b_1:=d(v_1,o_1)$, $a_2:=d(u_2,o_2)$, $b_2:=d(v_2,o_2)$, so that $\ell=\min(a_1,b_1)+s+\min(a_2,b_2)$. Conditioning on $(\omega_{o_1},\omega_{o_2})$ makes the four arms conditionally independent, giving
 \[
  \E_{\nu^+}[\omega_{u_1}\omega_{v_1}\mid\omega_{o_1}] = \big(m_*+\rho^{a_1}q_0(\omega_{o_1})\big)\big(m_*+\rho^{b_1}q_0(\omega_{o_1})\big) =: c_1 + \tilde{q}_1(\omega_{o_1}),
 \]
 where $c_1:=\E_{\nu^+}[\omega_{u_1}\omega_{v_1}]$ and $\tilde{q}_1(\omega_{o_1})$ is zero-mean with $|\tilde{q}_1|\le 6(\rho^{a_1}+\rho^{b_1})$ (since $|m_*|\le 1$ and $|q_0|\le 2$), and symmetrically $\E_{\nu^+}[\omega_{u_2}\omega_{v_2}\mid\omega_{o_2}]=c_2+\tilde{q}_2(\omega_{o_2})$ with $|\tilde{q}_2|\le 6(\rho^{a_2}+\rho^{b_2})$. Since the space of $\pi$-zero-mean functions on $\{\pm 1\}$ is $1$-dimensional and spanned by the $\rho$-eigenfunction $q_0$, we have $P^s\tilde{q}_2=\rho^s\tilde{q}_2$, whence $|\mathrm{Cov}_{\nu^+}(\tilde{q}_1(\omega_{o_1}),\tilde{q}_2(\omega_{o_2}))|=|\rho^s\langle\tilde{q}_1,\tilde{q}_2\rangle_\pi|\le\|\tilde{q}_1\|_\infty\|\tilde{q}_2\|_\infty\rho^s$. Hence
 \begin{align*}
  \big|\mathrm{Cov}_{\nu^+}(\omega_{u_1}\omega_{v_1},\,\omega_{u_2}\omega_{v_2})\big|
  &= \big|\mathrm{Cov}_{\nu^+}(\tilde{q}_1(\omega_{o_1}),\,\tilde{q}_2(\omega_{o_2}))\big| \\
  &\le 36(\rho^{a_1}+\rho^{b_1})(\rho^{a_2}+\rho^{b_2})\rho^s
  \le 144\,\rho^{\min(a_1,b_1)+s+\min(a_2,b_2)} = 144\,\rho^\ell.
 \end{align*}
 \item \emph{Overlapping geodesics $[u_1,v_1]\cap[u_2,v_2]=[o_1,o_2]$ of length $s\ge 0$:} Relabeling $(u_2,v_2)$ if necessary so that $u_1,u_2$ attach to $o_1$ (at distances $a_1,a_2\ge 0$) and $v_1,v_2$ attach to $o_2$ (at distances $b_1,b_2\ge 0$), we have $a_1+a_2$, $b_1+b_2$, $a_1+s+b_2$, and $b_1+s+a_2$ all $\ge\ell$. Conditioning on $(\omega_{o_1},\omega_{o_2})$ decouples all four arms conditionally independently:
 \[
  \E_{\nu^+}[\omega_{u_i}\omega_{v_i}\mid\omega_{o_1},\omega_{o_2}]
  = \big(m_*+\rho^{a_i}q_0(\omega_{o_1})\big)\big(m_*+\rho^{b_i}q_0(\omega_{o_2})\big)
  \qquad(i=1,2).
 \]
 By conditional independence of the arms given $(\omega_{o_1},\omega_{o_2})$,
 \[
  \mathrm{Cov}_{\nu^+}(\omega_{u_1}\omega_{v_1},\omega_{u_2}\omega_{v_2})
  = \mathrm{Cov}_{\nu^+}\!\left(\E_{\nu^+}[\omega_{u_1}\omega_{v_1}\mid\omega_{o_1},\omega_{o_2}],\;\E_{\nu^+}[\omega_{u_2}\omega_{v_2}\mid\omega_{o_1},\omega_{o_2}]\right).
 \]
 Expanding both products, the constant $m_*^2$ drops out of the covariance, and each of the $9$ remaining cross-covariance terms pairs an element of
 \[
  \big\{m_*\rho^{a_1}q_0(\omega_{o_1}),\,m_*\rho^{b_1}q_0(\omega_{o_2}),\,\rho^{a_1+b_1}q_0(\omega_{o_1})q_0(\omega_{o_2})\big\}
 \]
 with an element of
 \[
  \big\{m_*\rho^{a_2}q_0(\omega_{o_1}),\,m_*\rho^{b_2}q_0(\omega_{o_2}),\,\rho^{a_2+b_2}q_0(\omega_{o_1})q_0(\omega_{o_2})\big\}.
 \] Every pairing has either two $o_1$-factors (exponent $\ge a_1+a_2\ge\ell$), two $o_2$-factors (exponent $\ge b_1+b_2\ge\ell$), or one $o_1$-factor and one $o_2$-factor whose covariance contributes an extra $\rho^s$ (exponent $\ge\min(a_1+s+b_2,b_1+s+a_2)\ge\ell$), yielding $|\mathrm{Cov}_{\nu^+}(\omega_{u_1}\omega_{v_1},\omega_{u_2}\omega_{v_2})|\le C_1\rho^\ell$ with $C_1:=144$.
\end{itemize}
Letting $\nu^-$ be the spin-flip image of $\nu^+$ ($\omega\mapsto-\omega$), $\nu^-$ satisfies the identical specification with $\E_{\nu^-}[\omega_e]=-m_*$ and $\E_{\nu^-}[\omega_u\omega_v]=\E_{\nu^+}[\omega_u\omega_v]=m_*^2+O(\rho^{d(u,v)})$.

Set $\nu:=\frac{1}{2}(\nu^++\nu^-)$. Then $\nu$ is an $F_r$-invariant quasilocal Gibbs measure for the exact same specification $\gamma_u$ with $\E_\nu[\omega_e]=0$. For any asymptotically separated automorphisms $\phi_1,\phi_2\in\Aut(F_r)$ and any admissible symmetric or Ces\`aro walk $(\mu_n)$ (Definition~\ref{def:averaging}\textup{(i)--(ii)}), the single-action averages $Y_n(\omega):=\sum_{g\in F_r}\mu_n(g)\omega_{\phi_1(g)^{-1}}\omega_{\phi_2(g)^{-1}}$ (with $f(\omega)=\omega_e$ and left shift $(T^g\omega)_v=\omega_{g^{-1}v}$, so $d(\phi_1(g)^{-1},\phi_2(g)^{-1})=|\phi_1(g)\phi_2(g)^{-1}|_S$) satisfy $\E_{\nu^\pm}[Y_n]\to m_*^2$ (since $\mu_n(\{g:|\phi_1(g)\phi_2(g)^{-1}|_S\le R\})\to 0$ for every $R$) and $\mathrm{Var}_{\nu^\pm}(Y_n)\to 0$ (since for fixed $R$, $\sum_{g,h:d(\{\phi_1(g)^{-1},\phi_2(g)^{-1}\},\{\phi_1(h)^{-1},\phi_2(h)^{-1}\})\le R}\mu_n(g)\mu_n(h)\le 4|B_R|\|\mu_n\|_2^2\to 0$). Thus $Y_n\to m_*^2>0$ in $L^2(\nu)$ (and $\nu$-a.e.\ along a subsequence), violating pointwise factorization to $\E_\nu[\omega_e]^2=0$.

(b) Let $[G:H]=m<\infty$ and pick $A=\{0,1\}$ with $\rho=\mathrm{Ber}(1/2)$. On the commuting $G^2$-shift $(A^{(G/H)^2},\rho^{(G/H)^2},T_1,T_2)$, set $f(\omega):=\omega_{(H,H)}-\frac{1}{2}$ (so $\E[f]=0$). Then $f(T_1^g\omega)f(T_2^g\omega)=(\omega_{(g^{-1}H,H)}-\frac{1}{2})(\omega_{(H,g^{-1}H)}-\frac{1}{2})$, which equals $\frac{1}{4}$ identically whenever $g\in H$ and has expectation $0$ for $g\notin H$. Along any sequence $\mu_n$ assigning mass $\to\frac{1}{m}$ to each right coset of $H$ (noting $g^{-1}H=aH\iff g\in Ha^{-1}$), the averages $\sum_{g\in G}\mu_n(g)f(T_1^g\omega)f(T_2^g\omega)$ converge everywhere to
\[
 Z(\omega) := \frac{1}{m}\sum_{c\in G/H}\left(\omega_{(c,H)}-\frac{1}{2}\right)\left(\omega_{(H,c)}-\frac{1}{2}\right),
\]
which satisfies $\E[Z]=\frac{1}{4m}>0\ne 0=\E[f]^2$.

(c) Suppose a finite set $F\Subset G$ satisfies $\limsup_{n\to\infty}\mu_n(\{g\in G:\phi_1(g)\phi_2(g)^{-1}\in F\})>0$. By pigeonhole, some $h_0\in F$ has $\limsup_{n\to\infty}\mu_n(\{g:\phi_1(g)\phi_2(g)^{-1}=h_0\})=:\delta>0$. On the Bernoulli shift $(\{\pm 1\}^G,\mathrm{Ber}(1/2)^{\otimes G})$ with $(T^g\omega)_v=\omega_{g^{-1}v}$, set $f_1(\omega):=\omega_{h_0}$ and $f_2(\omega):=\omega_e$ (both zero-mean). Then $\E[f_1(T^{\phi_1(g)}\omega)f_2(T^{\phi_2(g)}\omega)]=\E[\omega_{\phi_1(g)^{-1}h_0}\omega_{\phi_2(g)^{-1}}]=\1_{\{\phi_1(g)\phi_2(g)^{-1}=h_0\}}$, so $\limsup_{n\to\infty}\E[\sum_{g\in G}\mu_n(g)f_1(T^{\phi_1(g)}\omega)f_2(T^{\phi_2(g)}\omega)]\ge\delta>0$, preventing convergence to $0=\E[f_1]\E[f_2]$.

(d) If $\supp(\mu)\subseteq K$ with $|K|<\infty$, then $\supp(\mu^{*2n})\subseteq K$ for all $n$, so $\|\mu^{*2n}\|_2^2\ge|K|^{-1}$ by Cauchy--Schwarz, and for $f(\omega)=\omega_e$ on $\{-1,+1\}^G$, $\sum_g\mu^{*2n}(g)f(T^g\omega)$ depends only on the finite set $K$ and never converges to $0$. On a bipartite Cayley graph with sign homomorphism $\chi:G\to\{\pm 1\}$ ($\chi(s)=-1$ for all $s\in\supp(\mu)$), we have $\sum_{g\in G}\mu^{*n}(g)\chi(g)=(-1)^n$, which oscillates between $+1$ and $-1$ as $n\to\infty$.

(e) Let $\MM=\overline{\bigotimes}_{u\in G}(M_2(\C),\vp_\lambda)$ with diagonal faithful state $\vp_\lambda(A):=\operatorname{Tr}(\operatorname{diag}(\frac{1}{1+\lambda},\frac{\lambda}{1+\lambda})A)$ ($\lambda\in(0,1]$), and let $x:=\sigma_x^{(e)}\otimes\bigotimes_{u\ne e}\1\in\AAcal_{\loc}$, where $\sigma_x=\begin{pmatrix}0 & 1\\ 1 & 0\end{pmatrix}$ is a self-adjoint unitary with $\vp_\lambda(\sigma_x)=0$. Under the left shift $\alpha_g(x)=\sigma_x^{(g)}$, for every finitely supported probability measure $\mu_n$ on $G$ with support $F\Subset G$, the pure product vector $\xi_F:=\bigotimes_{u\in F}\frac{1}{\sqrt{2}}\binom{1}{1}\in\bigotimes_{u\in F}\C^2$ is a simultaneous $+1$-eigenvector of $\alpha_g(x)$ for every $g\in F$, whence $(\sum_{g\in F}\mu_n(g)\alpha_g(x))\xi_F=\xi_F$ and $\|\sum_{g\in F}\mu_n(g)\alpha_g(x)\|_\infty=1$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}